\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[letterpaper,margin=1.2in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage{etoolbox}
\usepackage{tikz}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\makeatletter
\appto\th@plain{\thm@preskip=9.5pt plus 3pt minus 2pt\relax\thm@postskip=\thm@preskip}
\appto\th@plain{\@setpar{\if@newlist\else{\@@par}\nobreak\fi}}
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.3\linespacing\@plus.7\linespacing}{.65\linespacing}{\normalfont\scshape\centering}}
\makeatother
\newcommand{\keeptogether}{\interlinepenalty=10000\predisplaypenalty=10000\postdisplaypenalty=10000\relax}
\AtBeginEnvironment{theorem}{\keeptogether}
\AtBeginEnvironment{lemma}{\keeptogether}
\AtBeginEnvironment{proposition}{\keeptogether}
\AtBeginEnvironment{corollary}{\keeptogether}

\newcommand{\E}{\mathbb{E}}
\newcommand{\abs}[1]{\lvert #1\rvert}

\hypersetup{pdftitle={A proof of the odd-majority conjecture of Ky and Dang for first-level Fourier coefficients},pdfauthor={David Turturean}}

\begin{document}

\title[The odd-majority conjecture of Ky and Dang]{A proof of the odd-majority conjecture\\ of Ky and Dang\\ for first-level Fourier coefficients}
\author{David Turturean}
\email{davidturturean@gmail.com}

\begin{abstract}
Let $g$ be a function on $\{-1,1\}^n$ with values in $[-1,1]$, and let $a_i$ be the absolute value of the
mean of $x_i\,g(x)$ under the uniform distribution. For odd $j$ let
$b_j=2^{1-j}\binom{j-1}{(j-1)/2}$, the value of $a_i$ for the majority function of $j$ coordinates, and let $P$
be the piecewise linear function on $[0,1]$ with $P(0)=0$ and $P(b_j)=1/j$ for all odd $j$. Ky and Dang
conjectured that $\sum_iP(a_i)\le1$ in every dimension, with equality exactly for the majority functions of
an odd number of coordinates, up to changes of sign of the coordinates. We prove this conjecture.

Ky and Dang proved the conjecture when the largest $a_i$ is below an absolute constant that is not
explicit, when it is at least $\frac12$, and for $n\le24$. They also proved a version with a smooth function
in place of $P$, by comparing $g$ along a path of biased product measures. That comparison produces a
nonnegative remainder, which their proof discards. They asked whether the remainder is always large enough
to close the gap between the smooth version and the conjecture, and they proved an estimate of
the remainder for two coordinates. With the theorem the answer to their question is yes, because equality in the conjecture forces an odd majority. Our proof uses
their comparison, their estimate, and an equivalent form of the conjecture for sums of independent signs,
also due to them. The proof has three main new parts. If, for some odd $N\ge3$, the $N$th largest of the numbers $a_i$ is at
least $b_{N+2}$, we prove the conjecture with a random chain of sign vectors, which Ky and Dang used for
another question, and with bounds for the distance of a sum of signs to the even integers. We bound the
remainder from below in terms of the squares of many small coefficients, using a bounded vector field on
the cube. We then sum the terms of the remainder over the large coefficients. Four steps of the proof rest
on computations with many cases, in exact rational arithmetic.

By a proposition of Ky and Dang, the theorem gives, for every nondecreasing convex function $\Psi$ on
$[0,1]$ with $\Psi(0)=0$, the supremum of $\sum_i\Psi(a_i)$ over all $n$ and $g$: it is the supremum of
$j\,\Psi(b_j)$ over the odd $j$.
\end{abstract}

\maketitle

\begin{samepage}
\section*{AI disclosure}

The proof of Theorem~\ref{thm:main} given in this paper, apart from the parts attributed to Ky and Dang or to Ky,
was obtained using \mbox{GPT-6.3-Astra}. The text was written by Claude Fable~5.2, which also wrote the
program for the computations of Section~\ref{sec:checks} and the comparisons with the work of Ky and Dang.
David Turturean is responsible for the paper.\par
\end{samepage}

\linespread{1.08}\selectfont

\section{Introduction}\label{sec:intro}

\subsection*{The theorem}
Let $X=(X_1,\dots,X_n)$ be uniformly distributed on $\{-1,1\}^n$. For a function
$g\colon\{-1,1\}^n\to[-1,1]$ let
\[
 a_i=\bigl|\E[X_i\,g(X)]\bigr|\qquad(1\le i\le n)
\]
be the absolute values of its Fourier coefficients of the first level. An \emph{odd majority} is a function
$x\mapsto\operatorname{sign}\bigl(\sum_{i\in S}\epsilon_ix_i\bigr)$ with a set $S\subset\{1,\dots,n\}$ of odd
cardinality and signs $\epsilon_i\in\{-1,1\}$. For odd $j\ge1$ let
\[
 b_j=2^{1-j}\binom{j-1}{(j-1)/2} .
\]
An odd majority with $\abs S=j$ has $a_i=b_j$ for $i\in S$ and $a_i=0$ otherwise. Let
$P\colon[0,1]\to[0,1]$ be the function with $P(0)=0$ and $P(b_j)=1/j$ for all odd $j\ge1$ that is linear
on each interval $[b_{j+2},b_j]$. It is continuous, strictly increasing and convex, and $\sum_iP(a_i)=1$ for every
odd majority. The first values are $b_1=1$, $b_3=\frac12$, $b_5=\frac38$, so
$P(a)=\frac43a-\frac13$ on $[\frac12,1]$ and $P(a)=\frac{16}{15}a-\frac15$ on $[\frac38,\frac12]$. The
following statement is Conjecture~1 of Ky and Dang \cite[Section~2.1]{KD}.

\begin{theorem}[Conjectured by Ky and Dang {\cite[Conjecture~1]{KD}}]\label{thm:main}
For every $n\ge1$ and every function $g\colon\{-1,1\}^n\to[-1,1]$,
\begin{equation}\label{eq:main}
 \sum_{i=1}^nP(a_i)\le1 .
\end{equation}
Equality holds if and only if $g$ is an odd majority.
\end{theorem}

\subsection*{Results of Ky and Dang, and the method of proof}
The conjecture, its equivalent forms, the strategy of the proof and several of its cases are due to Ky and
Dang. Their paper \cite{KD} states the conjecture and its consequences, and their technical supplement
\cite{KDS} contains the following results on it.
\begin{itemize}
\item The inequality $\sum_iB^{-1}(a_i)\le1$ for a smooth concave function $B$ with $B(1/j)=b_j$ for all
odd $j$, with equality exactly for the odd majorities \cite[Theorem~III.2.1]{KDS}. Here
$B^{-1}\le P$, with equality at the points $b_j$. The proof compares the means of $g$ under two product
measures along a path and discards a nonnegative remainder. A consequence is the sharp bound
$\sum_ia_i^2\le j\,b_j^2$ if $\max_ia_i\le b_j$ for an odd $j$ \cite[Corollary~III.2.2]{KDS}.
\item Theorem~\ref{thm:main} for all $g$ with $\max_ia_i\le\eta$, where $\eta>0$ is an absolute constant
that is not explicit \cite[Theorem~III.1.3]{KDS}, and for all $g$ with $\max_ia_i\ge\frac12$, by a
computer-assisted proof \cite[Theorem~III.10.1]{KDS}. For $n\le24$ they prove by computer two stronger
inequalities, Conjectures~2 and~3 of \cite{KD}, which they conjecture for all $n$ \cite[Theorem~B.1]{KDS}.
\item The equivalence of \eqref{eq:main} with a family of inequalities for sums of independent signs, called
the dual inequality in this paper \cite[Proposition~III.1.2]{KDS}, and a proof of the dual inequality
outside a range of a parameter \cite[Proposition~III.2.3]{KDS}.
\item A lower bound for the remainder of the comparison in terms of the difference of two coefficients
\cite[(III.2.4)]{KDS}. Suppose that $g$ is increasing with positive coefficients and that
$\sum_iP(a_i)=1$. Ky and Dang ask whether the remainder is then at least $1-L(a)$, where $L(a)$ is the
integral in \eqref{eq:pathineq} below, and they remark that a positive answer would prove the conjecture
\cite[p.~222 and Section~III.2.1]{KDS}. The number $1-L(a)$ is at most the loss
$\sum_iP(a_i)\,\bigl(1-a_i/B(P(a_i))\bigr)$ that arises when $B^{-1}$ is replaced by $P$. We compare the
remainder with this loss.
\end{itemize}
We prove the dual inequality for several families of weights and follow the strategy of Ky and Dang for
the remaining functions. Sections~\ref{sec:prelim} and~\ref{sec:path} give what is used from \cite{KD} and
\cite{KDS}, with proofs. The proof of Theorem~\ref{thm:main} uses no statement of \cite{KD} or \cite{KDS}
that is not proved in this paper. In particular it does not use their computer-assisted results.

By a reduction of Ky and Dang it is enough to treat an increasing function $g$
with positive coefficients and $\sum_iP(a_i)=1$. For such $g$ their comparison gives
$\sum_i(C_i-D_i)\le0$, where $C_i\ge0$ is the part of the remainder that belongs to the coordinate $i$ and
$D_i\ge0$ is the loss at $a_i$. If some $a_i$ is at least $\frac12$, or if for some odd $N\ge3$ at least $N$
of the coefficients are at least $b_{N+2}$, the theorem follows from the dual inequality
(Sections~\ref{sec:order} and~\ref{sec:half}). In the remaining case consider the coordinates $i$ for which
$C_i-D_i$ is at most a small multiple of $P(a_i)^3$. For each of them let $k$ be the odd number with
$b_k\le a_i<b_{k-2}$, and take a coordinate $i$ for which $k$ is least. There are two lower bounds for
$C_i$, one from a single other coefficient (Lemma~\ref{lem:second}) and one from many small coefficients
(Theorem~\ref{thm:block}). They show that no coefficient lies between $\beta_k/k$ and $b_{k+2}$, where
$\beta_k$ is $0.84$ or $0.9$, and that the squares of the coefficients below $\beta_k/k$ have a small sum.
So the coefficients split into a head and a small tail. For $k\le13$ the possible heads form a finite set,
and the dual inequality is proved for each of them (Theorem~\ref{thm:smalltail}). For $k\ge15$ the sum of
$C_i-D_i$ over the head is larger than the sum of $D_i$ over the tail, which contradicts the comparison.

We did not find the following parts of the proof in \cite{KD} or \cite{KDS}.
\begin{itemize}
\item Theorem~\ref{thm:orderdual} and Corollary~\ref{cor:order}: the inequality \eqref{eq:main}, with its
case of equality, whenever for some odd $N\ge3$ at least $N$ of the numbers $a_i$ are at least
$b_{N+2}$. The proof uses a random chain of sign vectors (Lemma~\ref{lem:chain}) and bounds for the mean
squared distance of a sum of signs to the even integers (Lemma~\ref{lem:rows}). A chain of this kind, with
equal weights, and an inequality along it are in \cite[Sections~V.5.1 and~V.5.2]{KDS}, where they are used for another
purpose. Lemma~\ref{lem:chain} extends that inequality to unequal weights and to a sum to which an
independent real random variable is added.
\item Proposition~\ref{prop:three}: another proof of the case $\max_ia_i\ge\frac12$, in the dual form.
\item Theorems~\ref{thm:two} and~\ref{thm:smalltail}: the dual inequality for lists $l_1,\dots,l_m$ whose
entries lie in $\{k,k+2\}$, or are at most $k+2$ with $k\le13$, apart from a tail of larger entries. The
weights of the tail and the sum of $1/l_i$ over it are assumed to be small.
\item Lemma~\ref{lem:segment}: explicit bounds for the terms $D_i$ of the loss. Two of them rest on an integral formula, an inequality for the
hyperbolic tangent and a polynomial bound of \cite[Section~III.7.3]{KDS}.
\item Theorem~\ref{thm:block}: a lower bound for one term of the remainder when the squares of many
coefficients much smaller than $a_i$ have a sum that is not too small.
\item Section~\ref{sec:main}: a bound for one term of the remainder in closed form, obtained by
integrating the estimate of Ky and Dang for two coordinates, the division of the coefficients into a head
and a tail, and the summation over the head.
\end{itemize}
Further points of contact with \cite{KDS} are named where they occur. With Theorem~\ref{thm:main} the question
of Ky and Dang quoted above has an affirmative answer: if $g$ is increasing with positive coefficients and
$\sum_iP(a_i)=1$, then $g$ is an odd majority, and for an odd majority the remainder, the number
$1-L(a)$ and the loss all vanish.

Four steps of the proof rest on computations with many cases, all in exact rational arithmetic:
Lemma~\ref{lem:separation} for $k\le23$, Lemma~\ref{lem:headentry} for $13\le q\le159$,
Theorem~\ref{thm:smalltail}, and Theorem~\ref{thm:block} for $k\le39$. In addition the proof uses numerical
inequalities between explicit numbers. Section~\ref{sec:checks} states what is computed, in a form from
which the computations can be repeated. A program that performs them accompanies the paper.

\subsection*{Consequences}
The first three statements below were proved by Ky and Dang to follow from their conjecture
\cite[Proposition~1]{KD}, \cite[Proposition~III.1.2]{KDS}. Their proofs are recalled in
Section~\ref{sec:conseq}. For odd $l\ge3$ let $w_l=2/(l\,b_l)$.

\begin{corollary}[Dual inequality, Ky and Dang; the lists with equality are added]\label{cor:dual}
Let $l_1,\dots,l_m$ be odd integers with $l_i\ge3$, and let $X_1,\dots,X_m$ be independent signs with mean
$0$. Then
\[
 \E\Bigl|\sum_{i=1}^mw_{l_i}X_i\Bigr|\le1+\sum_{i=1}^m\frac1{l_i} .
\]
Equality holds if and only if $m$ is odd and every $l_i$ is $m$ or $m+2$.
\end{corollary}

The inequality of Corollary~\ref{cor:dual} is the form of the conjecture given in
\cite[Proposition~III.1.2]{KDS}. We did not find the description of the lists with equality in \cite{KD} or \cite{KDS}.

\begin{corollary}[Convex functions of the coefficients; Ky and Dang]\label{cor:convex}
Let $\Psi\colon[0,1]\to[0,\infty)$ be nondecreasing and convex with $\Psi(0)=0$. Then
\[
 \sup_{n,\,g}\ \sum_{i=1}^n\Psi(a_i)=\sup_{j\ \mathrm{odd}}\ j\,\Psi(b_j),
\]
where the supremum on the left is over all $n\ge1$ and all $g\colon\{-1,1\}^n\to[-1,1]$.
\end{corollary}

\begin{corollary}[The mean and the weight of the first level; Ky and Dang]\label{cor:mean}
For every $g\colon\{-1,1\}^n\to[-1,1]$,
\[
 P\bigl(\abs{\E g(X)}\bigr)+\sum_{i=1}^nP(a_i)\le1 .
\]
If $0<t\le1$ and $a_i\le t$ for all $i$, then
$\sum_ia_i^2\le\bigl(1-P(\abs{\E g(X)})\bigr)\,t^2/P(t)$.
\end{corollary}

In \cite{KD} the statements of Corollaries~\ref{cor:convex} and~\ref{cor:mean} are derived from the
conjecture. The case $t=b_j$, $\E g(X)=0$ of the second statement of Corollary~\ref{cor:mean} was proved by
Ky and Dang without the conjecture \cite[Corollary~III.2.2]{KDS}. Ky and Dang also deduce from the
conjecture that at most $\lfloor(1-P(\abs{\E g(X)}))/P(t)\rfloor$ of the numbers $a_i$ are at least $t$, for
$0<t\le1$ \cite[Proposition~II.2.2]{KDS}. This follows from the first statement of
Corollary~\ref{cor:mean}, because $P$ is increasing.

We did not find the last two corollaries in \cite{KD} or \cite{KDS}. They follow from
Corollary~\ref{cor:mean} by conditioning on independent characters, which is a standard device. For a function $f$ on $\{-1,1\}^N$ and
$y\in\{0,1\}^N$ let $\widehat f(y)=\E\bigl[f(X)\prod_{i:\,y_i=1}X_i\bigr]$. We regard $\{0,1\}^N$ as a vector
space over the field with two elements.

\begin{corollary}[Affinely independent frequencies]\label{cor:affine}
Let $f\colon\{-1,1\}^N\to[-1,1]$, and let $y_0,\dots,y_m\in\{0,1\}^N$ be affinely independent over the field
with two elements. Then
\[
 \sum_{r=0}^mP\bigl(\abs{\widehat f(y_r)}\bigr)\le1 .
\]
\end{corollary}

\begin{corollary}[Fourier weight on a greedy independent set]\label{cor:greedy}
Let $f\colon\{-1,1\}^N\to\{-1,1\}$, and let $M=\max_y\widehat f(y)^2$. List the elements $y$ of
$\{0,1\}^N$ in an order in which $\widehat f(y)^2$ does not increase, and let $\mathcal I$ be the set of the
$y$ that are not in the affine span of the elements listed before them. Then
\begin{equation}\label{eq:labels}
 \sum_{y\in\mathcal I}\widehat f(y)^2\le\frac M{P(\sqrt M)} .
\end{equation}
If $N$ is odd and $f$ is the majority function of the $N$ coordinates, equality holds in every such order.
\end{corollary}

\subsection*{Earlier work}
For real numbers $v_1,\dots,v_n$ and $g$ with values in $[-1,1]$,
\[
 \sum_iv_i\,\widehat g(i)=\E\Bigl[g(X)\sum_iv_iX_i\Bigr]\le\E\Bigl|\sum_iv_iX_i\Bigr| ,
\]
where $\widehat g(i)=\E[X_i\,g(X)]$. So the vectors $(\widehat g(i))_i$ form the convex set whose support
function is $v\mapsto\E\abs{\sum_iv_iX_i}$ \cite[Section~II.17.1]{KDS}. For equal weights this is the classical fact that the majority
functions maximize $\sum_i\widehat f(i)$ \cite[Theorem~2.33]{OD}. Gopalan, Nisan and Roughgarden studied
this set, with the mean as a further coordinate and for functions with values in $[0,1]$. They computed its
support function and proved that its vertices
correspond to the halfspaces, and linear optimization over it and membership in it are $\#P$-hard
\cite[Lemma~5.4, Theorems~5.5 and~5.6]{GNR}. Theorem~\ref{thm:main} is an explicit nonlinear inequality
valid on the whole set, and Corollary~\ref{cor:convex}, in the form due to Ky and Dang, says that it
determines the largest value of every sum $\sum_i\Psi(a_i)$ with $\Psi$ convex and nondecreasing. The dual
inequality is a family of upper bounds of Khintchine type, for weights from the set
$\{w_3,w_5,\dots\}$, with equality for the lists described in Corollary~\ref{cor:dual}.

Bounds for the weight $\sum_ia_i^2$ of the first level in terms of the largest coefficient or of the
influences go back at least to a theorem of Khot, Kindler, Mossel and O'Donnell
\cite[Theorem~6 of the report version]{KKMO}: if all influences are at most $\delta$, then
$\sum_ia_i^2\le2/\pi+C\delta$. It rests on an inequality of
K\"onig, Sch\"utt and Tomczak-Jaegermann \cite{KST}. Yu \cite[Theorem~2]{Yu} proved the bound
$2/\pi+C\,t^2$ for functions with values in $\{-1,1\}$ and $t=\max_ia_i$ small, with an absolute constant
$C$, and showed that the order $t^2$ is optimal. Ky and Dang \cite[Corollary~III.2.2]{KDS} and Ky \cite[Lemma~A.1]{Ky} proved, in different ways, that
\[
 \E\Bigl|\sum_id_iX_i\Bigr|\le N\,B(1/N)\qquad\text{if }\abs{d_i}\le1\text{ for all }i\text{ and }
 N=\sum_id_i^2\ge1 ,
\]
with equality exactly if the nonzero $d_i$ have absolute value $1$ and their number is odd. Here $B$ is the
function of \eqref{eq:B} below. Ky and Dang also proved that $\sum_ia_i^2\le t^2/B^{-1}(t)$ whenever
$\max_ia_i\le t$ and $0<t\le1$ \cite[Corollary~III.2.2]{KDS}. This follows from the display with
$d_i=\widehat g(i)/t$ if $\sum_ia_i^2\ge t^2$, and it is trivial otherwise. Ky deduces
$\sum_ia_i^2<2/\pi+\frac12t^2$ for $t=\max_ia_i$ \cite[Proposition~13.1]{Ky}. The second statement of
Corollary~\ref{cor:mean} has $P$ in place of $B^{-1}$. Since $P\ge B^{-1}$ on $(0,1]$, with equality exactly at the
points $b_j$, the two bounds agree for $\E g(X)=0$ and $t=b_j$, and the bound of
Corollary~\ref{cor:mean} is smaller for all other $t$. For functions with values in $\{-1,1\}$, Ky also proved
$\sum_ia_i^2\le\frac34$ if $\max_ia_i\le\frac34$ \cite[(3.2)]{Ky}.

The proof of the inequality displayed above in \cite{Ky} bounds $\abs x$ from above by an integral of cosines
that equals $\abs x$ exactly at the odd integers. In \cite[Section~10, p.~30]{Ky} the squared distance of a
sum of signs to the odd integers is bounded from below by polynomials in the cosine of $\pi$ times the sum,
whose means are computed from products of cosines. Section~\ref{sec:lattice} below uses this device with
polynomials of degree one. We did not find the estimate of Lemma~\ref{lem:rows} in \cite{Ky}. A coupling
of the layers of the cube by nested initial segments of a random order is used in \cite[Section~10.1]{Ky},
and the chain of Section~\ref{sec:chain}, which we take from \cite[Sections~V.5.1 and~V.5.2]{KDS}, is of
this kind.

For the conjecture itself we know of no results other than those of Ky and Dang. Besides the results listed
above they verified it by computer for the signs of sums $\sum_ik_ix_i$ with positive integers $k_i$ of odd
sum at most $127$ \cite[Proposition~III.11.1]{KDS}, and they proved a version in which a Gaussian variable is
added to the signs and carries a sufficiently large coefficient \cite[Theorem~III.6.1]{KDS}.

\subsection*{Notation}
Throughout, $X=(X_1,\dots,X_n)$ is uniformly distributed on $\{-1,1\}^n$, and sums and products over $i$
or $j$ without a range run over all coordinates, or over all positions of a list. The words head and tail,
and letters such as $T$, $\theta$, $s$, $u$, $Y$, $Z$ and $J$, are defined anew in each section in which
they occur.

\section{The function \texorpdfstring{$P$}{P}, its supporting lines and the dual inequality}\label{sec:prelim}

The definitions and statements of this section are those of Ky and Dang \cite[Section~2.1]{KD},
\cite[Sections~III.1 and~III.2]{KDS}, in the notation of this paper, with two exceptions. The majority
condition and the statements on equality in Proposition~\ref{prop:dual} are not stated in \cite{KDS} and are
proved here, and Lemma~\ref{lem:alpha} collects elementary bounds. The recurrence for $\alpha_j$ is
that of \cite[Lemma~III.6.2]{KDS} in another normalization, and the proof of that lemma contains the bound
$\alpha_j<1-\frac1{2j}+\frac1{4j^2}$ for odd $j\ge3$, which is slightly weaker than the first inequality of
Lemma~\ref{lem:alpha}.

\subsection*{The numbers $b_j$, $w_j$ and $\alpha_j$}
The signs $X_1,\dots,X_n$ are independent with mean $0$, and $\E$ denotes the mean. For a function $g$ on $\{-1,1\}^n$ and
$1\le i\le n$ put
\[
 \widehat g(i)=\E[X_i\,g(X)],\qquad a_i=\abs{\widehat g(i)} .
\]
For odd $j\ge1$ let
\begin{equation}\label{eq:bj}
 b_j=2^{1-j}\binom{j-1}{(j-1)/2},\qquad w_j=\frac2{j\,b_j},\qquad \alpha_j=\frac{j\,w_j^2}{2\pi}.
\end{equation}
So $b_1=1$, $b_3=\frac12$, $b_5=\frac38$, $b_7=\frac5{16}$, and $w_3=\frac43$, $w_5=\frac{16}{15}$,
$w_7=\frac{32}{35}$. The number $b_j$ is the probability that $j-1$ independent signs have sum $0$. From
\eqref{eq:bj},
\begin{equation}\label{eq:ratios}
 \frac{b_{j+2}}{b_j}=\frac j{j+1},\qquad\frac{w_{j+2}}{w_j}=\frac{j+1}{j+2},\qquad
 \frac{\alpha_{j+2}}{\alpha_j}=\frac{(j+1)^2}{j\,(j+2)}=1+\frac1{j\,(j+2)} .
\end{equation}
So $b_j$ and $w_j$ decrease and $\alpha_j$ increases with $j$. By Stirling's formula
$j\,b_j^2\to2/\pi$, so $\alpha_j=2/(\pi\,j\,b_j^2)\to1$, and by \eqref{eq:ratios}
\begin{equation}\label{eq:alphaprod}
 \frac1{\alpha_j}=\prod_{m\ge0}\Bigl(1+\frac1{(j+2m)(j+2m+2)}\Bigr),\qquad
 \sum_{m\ge0}\frac1{(j+2m)(j+2m+2)}=\frac1{2j} .
\end{equation}

\begin{lemma}[Bounds for $\alpha_j$]\label{lem:alpha}
For odd $j\ge1$,
\[
 1+\frac1{2j}\le\frac1{\alpha_j}\le e^{1/(2j)},\qquad\text{and}\qquad e^{1/(2j)}<1+\frac1{2(j-1)}\quad
 \text{if }j\ge3 .
\]
For odd $j\le k$,
\[
 \frac{\alpha_k}{\alpha_j}\ge1+\frac12\Bigl(\frac1j-\frac1k\Bigr).
\]
Consequently $\frac2\pi<j\,b_j^2\le\frac2\pi\bigl(1+\frac1{2(j-1)}\bigr)$ for $j\ge3$, and $w_j^2<2\pi/j$.
\end{lemma}

\begin{proof}
A product of factors $1+x_m$ with $x_m\ge0$ lies between $1+\sum x_m$ and $\exp(\sum x_m)$. With
\eqref{eq:alphaprod} this gives the first two inequalities, and $e^x\le1/(1-x)$ for $0\le x<1$ gives
$e^{1/(2j)}\le2j/(2j-1)<1+1/(2(j-1))$. By \eqref{eq:ratios}, $\alpha_k/\alpha_j$ is the product of the factors
$1+1/(m(m+2))$ over the odd $m$ with $j\le m<k$, and the sum of the numbers $1/(m(m+2))$ over these $m$ is
$\frac12(1/j-1/k)$. The last sentence follows from $j\,b_j^2=2/(\pi\alpha_j)$ and
$w_j^2=2\pi\alpha_j/j$ with $\alpha_j<1$.
\end{proof}

We write
\begin{equation}\label{eq:alphaprime}
 \alpha_j'=\frac1{\alpha_j}-1,\qquad\text{so that}\qquad\frac1{2j}\le\alpha_j'<\frac1{2(j-1)}\quad(j\ge3).
\end{equation}

\subsection*{The function $P$}
The function $P$ of the Introduction is linear on each interval
$[b_j,b_{j-2}]$, $j\ge3$ odd. By \eqref{eq:ratios} the slope on
$[b_j,b_{j-2}]$ is
\[
 \frac{1/(j-2)-1/j}{b_{j-2}-b_j}=\frac{2}{j\,(j-2)}\cdot\frac{j-2}{b_j}=w_j ,
\]
so that
\begin{equation}\label{eq:Pline}
 P(a)=w_j\,a-\frac1j\qquad(b_j\le a\le b_{j-2},\ j\ge3\text{ odd}).
\end{equation}
Since $b_j\to0$ and $P(b_j)\to0$, the function $P$ is continuous at $0$. Its slopes $w_j$ are positive and
increase with $a$, so $P$ is strictly increasing and convex, and every line in \eqref{eq:Pline} lies on or
below the graph of $P$ on all of $[0,1]$:
\begin{equation}\label{eq:Psup}
 P(a)=\max\Bigl(0,\ \sup_{l\ge3\text{ odd}}\Bigl(w_l\,a-\frac1l\Bigr)\Bigr)\qquad(0\le a\le1).
\end{equation}
For $0<a\le1$ an odd $l\ge3$ with $P(a)=w_l\,a-1/l$ is called an \emph{active index} of $a$. Every
$a\in(0,1]$ has one or two active indices, and $l$ is an active index of $a$ exactly if
$b_l\le a\le b_{l-2}$.

Let $g$ be an odd majority with the set $S$ and the signs $\epsilon_i$, and let $\abs S=j$. Then
$a_i=b_j$ for $i\in S$: given the other $j-1$ signs of $S$, the function changes with $x_i$
exactly if their signed sum is $0$. For $i\notin S$, $a_i=0$. So $\sum_iP(a_i)=j\cdot\frac1j=1$ for every odd majority. Also
\begin{equation}\label{eq:absmaj}
 \E\Bigl|\sum_{i=1}^jX_i\Bigr|=j\,b_j\qquad(j\text{ odd}),
\end{equation}
because the left side is $\sum_i\E[X_i\operatorname{sign}(X_1+\dots+X_j)]$.

\subsection*{The dual inequality}
For a finite list $l_1,\dots,l_m$ of odd integers $l_i\ge3$, repetitions allowed, consider the inequality
\begin{equation}\label{eq:dual}
 \E\Bigl|\sum_{i=1}^mw_{l_i}X_i\Bigr|\le1+\sum_{i=1}^m\frac1{l_i} .
\end{equation}
We say that \eqref{eq:dual} holds \emph{with the majority condition} if it holds and if, in the case of
equality, $m$ is odd and $\sum_iw_{l_i}x_i$ has the sign of $\sum_ix_i$ at every point
$x\in\{-1,1\}^m$. In particular the weighted sum then vanishes nowhere. The condition is used in
Proposition~\ref{prop:dual} to show that a function with equality is an odd majority.

\begin{proposition}[Ky and Dang {\cite[Proposition~III.1.2]{KDS}}; the case of equality added]\label{prop:dual}
Let $g\colon\{-1,1\}^n\to[-1,1]$, let $I$ be the set of the coordinates $i$ with $a_i>0$, and for $i\in I$ let
$l_i$ be an active index of $a_i$. Then
\begin{equation}\label{eq:primaldual}
 \sum_{i=1}^nP(a_i)\le\E\Bigl|\sum_{i\in I}w_{l_i}X_i\Bigr|-\sum_{i\in I}\frac1{l_i} .
\end{equation}
If \eqref{eq:dual} holds with the majority condition for the list $(l_i)_{i\in I}$, then
$\sum_iP(a_i)\le1$, and equality holds only if $g$ is an odd majority. Conversely, if
$\sum_iP(a_i)\le1$ for all $n$ and all $g$, then \eqref{eq:dual} holds for every list.
\end{proposition}

\begin{proof}
Let $\epsilon_i$ be the sign of $\widehat g(i)$ for $i\in I$. By \eqref{eq:Pline},
\[
 \sum_iP(a_i)=\sum_{i\in I}\Bigl(w_{l_i}a_i-\frac1{l_i}\Bigr)
 =\E\Bigl[g(X)\sum_{i\in I}w_{l_i}\epsilon_iX_i\Bigr]-\sum_{i\in I}\frac1{l_i},
\]
and $\abs g\le1$ gives \eqref{eq:primaldual}, because $(\epsilon_iX_i)_{i\in I}$ has the same distribution
as $(X_i)_{i\in I}$. Suppose that \eqref{eq:dual} holds with the majority condition for $(l_i)_{i\in I}$. Then
$\sum_iP(a_i)\le1$. If $\sum_iP(a_i)=1$, then equality holds in \eqref{eq:dual}, so $\abs I$ is odd and
$Y=\sum_{i\in I}w_{l_i}\epsilon_iX_i$ has the sign of $\sum_{i\in I}\epsilon_iX_i$ everywhere and does not
vanish. Equality also holds in $\E[g(X)\,Y]\le\E\abs Y$, and since $\abs g\le1$ and $Y\ne0$ this forces
$g(x)=\operatorname{sign}\bigl(\sum_{i\in I}\epsilon_ix_i\bigr)$ at every point $x$. So $g$ is an odd
majority.

Conversely let $l_1,\dots,l_m$ be a list and let $g$ be the sign of $\sum_iw_{l_i}x_i$, with the value $1$
where the sum is $0$. Then $\E\abs{\sum_iw_{l_i}X_i}=\sum_iw_{l_i}\widehat g(i)\le\sum_iw_{l_i}a_i$, and
$w_{l_i}a_i-1/l_i\le P(a_i)$ by \eqref{eq:Psup}. So the left side of \eqref{eq:dual} is at most
$\sum_i1/l_i+\sum_iP(a_i)$.
\end{proof}

\subsection*{The function $B$}
For $0<p\le1$ put
\begin{equation}\label{eq:B}
 B(p)=\frac{\Gamma\bigl(\frac1{2p}\bigr)}{\sqrt\pi\,\Gamma\bigl(\frac12+\frac1{2p}\bigr)} .
\end{equation}

\begin{lemma}[Ky and Dang {\cite[Section~III.2, proof of Corollary~III.2.2]{KDS}}]\label{lem:B}
For $0<p\le1$,
\begin{equation}\label{eq:Bseries}
 B(p)=\frac2\pi\int_0^1\frac{v^{1/p-1}}{\sqrt{1-v^2}}\,dv
 =\frac2\pi\sum_{m\ge0}b_{2m+1}\,\frac p{1+2mp} .
\end{equation}
The function $B$ is strictly increasing and strictly concave on $(0,1]$, $B(p)\to0$ as $p\to0$, and
$B(1/j)=b_j$ for every odd $j\ge1$. For $x>0$ and $0<p\le1$,
\begin{equation}\label{eq:betaint}
 \int_0^\infty\frac{1-(1+t^2x^2)^{-1/(2p)}}{t^2}\,dt=\frac x{B(p)} .
\end{equation}
\end{lemma}

\begin{proof}
Let $r=1/p$. The substitution $v^2=y$ gives
\[
 \int_0^1\frac{v^{r-1}}{\sqrt{1-v^2}}\,dv=\frac12\int_0^1y^{r/2-1}(1-y)^{-1/2}\,dy
 =\frac{\Gamma(r/2)\,\Gamma(1/2)}{2\,\Gamma((r+1)/2)},
\]
which is $\frac\pi2B(p)$. The binomial series of $(1-v^2)^{-1/2}$ is $\sum_{m\ge0}\binom{2m}m4^{-m}v^{2m}$,
with the coefficients $b_{2m+1}$, and $\int_0^1v^{r-1+2m}\,dv=1/(r+2m)=p/(1+2mp)$. This proves
\eqref{eq:Bseries}. Each function $p/(1+2mp)$ is strictly increasing, and it is strictly concave for
$m\ge1$. So $B$ is strictly increasing and strictly concave, and the integral shows $B(p)\to0$. For odd
$j$, the number $B(1/j)$ is $1$ for $j=1$, and by the functional equation of the gamma function it satisfies
the recurrence $b_{j+2}=b_j\,j/(j+1)$ of \eqref{eq:ratios}.

For \eqref{eq:betaint} substitute $t=v/x$ and integrate by parts:
\[
 \int_0^\infty\frac{1-(1+v^2)^{-r/2}}{v^2}\,dv=r\int_0^\infty(1+v^2)^{-r/2-1}\,dv
 =r\,\frac{\sqrt\pi\,\Gamma((r+1)/2)}{2\,\Gamma(r/2+1)}=\frac{\sqrt\pi\,\Gamma((r+1)/2)}{\Gamma(r/2)} .
\]
The boundary terms vanish because $1-(1+v^2)^{-r/2}$ is $O(v^2)$ at $0$ and bounded at infinity.
\end{proof}

By \eqref{eq:Pline} the inverse function of $P$ is linear on each interval $[1/j,1/(j-2)]$ and takes the
values $b_j$ at the points $1/j$. The concave function $B$ takes the same values at these points. So
\begin{equation}\label{eq:Babove}
 B(P(a))\ge a\qquad(0<a\le1),
\end{equation}
and for odd $l\ge3$ the line through $(1/l,b_l)$ and $(1/(l-2),b_{l-2})$ lies above $B$ outside the open
interval between these points:
\begin{equation}\label{eq:chord}
 B(p)\le\frac1{w_l}\Bigl(p+\frac1l\Bigr)\qquad\Bigl(0<p\le1,\ p\notin\Bigl(\frac1l,\frac1{l-2}\Bigr)\Bigr),
\end{equation}
with equality only for $p=1/l$ and $p=1/(l-2)$.

\section{The comparison of Ky and Dang along biased product measures}\label{sec:path}

The statements of this section are from \cite[Sections~II.17, III.2 and~III.2.1]{KDS}, except those on
equality in Proposition~\ref{prop:outside}, which we did not find there. The argument for equality in \eqref{eq:amgm} follows the proof of \cite[Corollary~III.2.2]{KDS}.

\subsection*{Increasing functions}
A function $g$ on $\{-1,1\}^n$ is \emph{increasing} if $g(x)\le g(y)$ whenever $x_i\le y_i$ for all $i$. For a
function $g$ on $\{-1,1\}^n$ and $1\le i\le n$ let
\[
 \partial_ig(x)=\tfrac12\bigl(g(x^{i\to1})-g(x^{i\to-1})\bigr),
\]
where $x^{i\to\pm1}$ is $x$ with the $i$th coordinate replaced by $\pm1$. The function $\partial_ig$ does not
depend on $x_i$, and $\widehat g(i)=\E\,\partial_ig(X)$. If $g$ is increasing, then $\partial_ig\ge0$ for
all $i$. The operators $\partial_i$ and $\partial_j$ commute.

We call $g\colon\{-1,1\}^n\to[-1,1]$ \emph{normalized} if $g$ is increasing, $\widehat g(i)>0$ for all $i$, and
$\sum_{i=1}^nP(\widehat g(i))=1$.

\begin{lemma}[Reduction; Ky and Dang {\cite[pp.~222, 274--275 and~286--287]{KDS}}]\label{lem:reduction}
Suppose that for every $n\ge1$ every normalized function on $\{-1,1\}^n$ is the function
$x\mapsto\operatorname{sign}(x_1+\dots+x_n)$, with $n$ odd. Then every $g\colon\{-1,1\}^n\to[-1,1]$
satisfies $\sum_iP(a_i)\le1$, and equality holds only if $g$ is an odd majority.
\end{lemma}

\begin{proof}
Let $g\colon\{-1,1\}^n\to[-1,1]$. Replacing $g(x)$ by $g(\epsilon_1x_1,\dots,\epsilon_nx_n)$ with suitable
signs $\epsilon_i$ changes no $a_i$ and makes all $\widehat g(i)\ge0$. Let $S$ be the set of the $i$ with
$\widehat g(i)>0$. If $S$ is empty there is nothing to prove. Let $g_1(x_S)$ be the mean of $g$ over the
coordinates outside $S$. It is a function on $\{-1,1\}^S$ with values in $[-1,1]$ and with
$\widehat g_1(i)=\widehat g(i)$ for $i\in S$.

For a coordinate $i\in S$ and a function $f$ on $\{-1,1\}^S$, let $f^{(i)}$ be the function with
$f^{(i)}(x^{i\to1})=\max\bigl(f(x^{i\to1}),f(x^{i\to-1})\bigr)$ and
$f^{(i)}(x^{i\to-1})=\min\bigl(f(x^{i\to1}),f(x^{i\to-1})\bigr)$. Then $f^{(i)}$ is increasing in the
coordinate $i$, and $\widehat{f^{(i)}}(i)=\E\abs{\partial_if}\ge\abs{\widehat f(i)}$. For $j\ne i$ we have
$\widehat{f^{(i)}}(j)=\widehat f(j)$, because the sum of the two values of $f$ on each pair
$x^{i\to1},x^{i\to-1}$ is unchanged. If $f$ is increasing in a coordinate $j\ne i$, then so is $f^{(i)}$,
because the maximum and the minimum of two functions that are increasing in $x_j$ are increasing in $x_j$.
Applying this operation for the coordinates of $S$ one after the other, we obtain from $g_1$ an increasing function
$g_2$ on $\{-1,1\}^S$ with values in $[-1,1]$ and $\widehat g_2(i)\ge\widehat g_1(i)>0$ for all $i\in S$.
Since $P$ is increasing,
\[
 \sum_{i=1}^nP(a_i)=\sum_{i\in S}P(\widehat g_1(i))\le\sum_{i\in S}P(\widehat g_2(i)) .
\]
Suppose that the right side is at least $1$. The function $s\mapsto\sum_{i\in S}P(s\,\widehat g_2(i))$ is
continuous and increasing on $[0,1]$ and vanishes at $0$, so it takes the value $1$ at some
$s\in(0,1]$. Then $s\,g_2$ is normalized. By hypothesis $\abs S$ is odd and
$s\,g_2(x)=\operatorname{sign}\bigl(\sum_{i\in S}x_i\bigr)$. Since $\abs{g_2}\le1$ this gives $s=1$. So the right
side is exactly $1$, and $\sum_iP(a_i)\le1$ in all cases.

Let $\sum_iP(a_i)=1$. Then the right side is $1$, $g_2$ is the majority on $S$, and the two sums over
$S$ in the last display are equal. Since $P$ is strictly increasing and
$\widehat g_1(i)\le\widehat g_2(i)$, this gives $\widehat g_1(i)=\widehat g_2(i)=b_{\abs S}$ for all
$i\in S$. By \eqref{eq:absmaj},
\[
 \E\Bigl[g_1(X)\sum_{i\in S}X_i\Bigr]=\abs S\,b_{\abs S}=\E\Bigl|\sum_{i\in S}X_i\Bigr| .
\]
Since
$\abs{g_1}\le1$ and the sum of an odd number of signs is not $0$, $g_1$ is the sign of this sum at every
point. The values of $g_1$ are means of values of $g$, which lie in $[-1,1]$, and they are $\pm1$. So $g$ does
not depend on the coordinates outside $S$ and equals $g_1$. With the signs $\epsilon_i$ restored, $g$ is an
odd majority.
\end{proof}

\subsection*{The path}
Let $g\colon\{-1,1\}^n\to[-1,1]$ be increasing, and put $a_i=\widehat g(i)\ge0$. For $t\ge0$ let
\begin{equation}\label{eq:HW}
 H(t)=\prod_{j=1}^n\bigl(1+t^2a_j^2\bigr)^{-1/2},\qquad
 W_i=W_i(t)=\sum_{j\ne i}X_j\operatorname{arsinh}(t\,a_j),
\end{equation}
and
\begin{equation}\label{eq:Ci}
 C_i=\int_0^\infty\frac{a_i\,H(t)}{1+t^2a_i^2}\;\E\bigl[\partial_ig(X)\,(\cosh W_i(t)-1)\bigr]\,dt\ \ge0 .
\end{equation}

\begin{proposition}[Ky and Dang {\cite[Theorem~III.2.1, (III.2.3) and Section~III.2.1]{KDS}}]\label{prop:path}
Let $g\colon\{-1,1\}^n\to[-1,1]$ be increasing with $a_i=\widehat g(i)$. Then
\begin{equation}\label{eq:pathineq}
 \int_0^\infty\frac{1-H(t)}{t^2}\,dt+\sum_{i=1}^nC_i\le1 .
\end{equation}
If $p_1,\dots,p_n$ are positive numbers with sum $1$, then
\begin{equation}\label{eq:amgm}
 \sum_{i=1}^n\frac{p_i\,a_i}{B(p_i)}\le\int_0^\infty\frac{1-H(t)}{t^2}\,dt ,
\end{equation}
and if equality holds in \eqref{eq:amgm} and some $a_i$ is positive, then all $a_i$ are equal and all $p_i$ are
equal to $1/n$.
\end{proposition}

\begin{proof}
For $m\in(-1,1)^n$ let $\E_m$ be the mean when $X_1,\dots,X_n$ are independent with
$\E_mX_i=m_i$. Since $\E_mf=\sum_xf(x)\prod_i\frac12(1+m_ix_i)$, the derivative of $\E_mf$ with respect
to $m_i$ is $\E_m\partial_if$. Let $z_j=\operatorname{arsinh}(t\,a_j)$ and
$m_j(t)=\tanh z_j=t\,a_j/\sqrt{1+t^2a_j^2}$, so that $m_j'(t)=a_j\,(1+t^2a_j^2)^{-3/2}$. With respect to the
uniform distribution, the coordinates other than $i$ have under $\E_{m(t)}$ the density
\[
 \prod_{j\ne i}(1+x_j\tanh z_j)=\prod_{j\ne i}\frac{e^{x_jz_j}}{\cosh z_j}
 =H(t)\,\sqrt{1+t^2a_i^2}\;e^{W_i},
\]
because $\cosh z_j=\sqrt{1+t^2a_j^2}$. Under $\E_{-m(t)}$ the density is the same with $e^{-W_i}$. So the function
$V(t)=\frac12\bigl(\E_{m(t)}g-\E_{-m(t)}g\bigr)$ has the derivative
\begin{equation}\label{eq:Vprime}
 V'(t)=\sum_{i=1}^n\frac{a_i\,H(t)}{1+t^2a_i^2}\;\E\bigl[\partial_ig\,\cosh W_i\bigr].
\end{equation}
Since $\E\,\partial_ig=a_i$ and $H'(t)=-t\,H(t)\sum_ia_i^2/(1+t^2a_i^2)$, the part of \eqref{eq:Vprime} with
$1$ in place of $\cosh W_i$ is $-H'(t)/t$, and the rest is the sum of the integrands of \eqref{eq:Ci}, which
are nonnegative because $\partial_ig\ge0$. Now $V(0)=0$ and $V(t)\le1$ for all $t$, so
\[
 \int_0^\infty\frac{-H'(t)}t\,dt+\sum_iC_i\le1 .
\]
An integration by parts gives $\int_0^\infty-H'(t)\,t^{-1}\,dt=\int_0^\infty(1-H(t))\,t^{-2}\,dt$: the
boundary terms $(1-H(t))/t$ vanish at $0$, where $1-H(t)=O(t^2)$, and at infinity. This proves
\eqref{eq:pathineq}.

By the inequality between the weighted arithmetic and geometric means,
\[
 H(t)=\prod_i\Bigl(\bigl(1+t^2a_i^2\bigr)^{-1/(2p_i)}\Bigr)^{p_i}\le\sum_ip_i\bigl(1+t^2a_i^2\bigr)^{-1/(2p_i)} .
\]
Subtract both sides from $1=\sum_ip_i$, divide by $t^2$, integrate, and use \eqref{eq:betaint} for the terms
with $a_i>0$. The terms with $a_i=0$ vanish. The result is \eqref{eq:amgm}. If equality holds, then the
functions $(1+t^2a_i^2)^{-1/(2p_i)}$ of $t$ coincide for all $i$. If some $a_i$ is positive, none of them is
the constant $1$, so all $a_i$ are positive, and the coefficients of $t^2$ and $t^4$ in their logarithms,
$-a_i^2/(2p_i)$ and $a_i^4/(4p_i)$, do not depend on $i$. So neither do $a_i$ and $p_i$.
\end{proof}

For a normalized function $g$ put
\begin{equation}\label{eq:Di}
 p_i=P(a_i),\qquad D_i=p_i\Bigl(1-\frac{a_i}{B(p_i)}\Bigr).
\end{equation}
Then $D_i\ge0$ by \eqref{eq:Babove}, and \eqref{eq:pathineq} and \eqref{eq:amgm} with $\sum_ip_i=1$ give
\begin{equation}\label{eq:CD}
 \sum_{i=1}^n\bigl(C_i-D_i\bigr)\le0\qquad(g\text{ normalized}).
\end{equation}
Ky and Dang ask whether the remainder $\sum_iC_i$ is always at least
$1-\int_0^\infty(1-H(t))\,t^{-2}\,dt$ when $\sum_iP(a_i)=1$, and remark that this would prove their
conjecture \cite[p.~222 and Section~III.2.1]{KDS}. By \eqref{eq:amgm} this number is at most $\sum_iD_i$.
Sections~\ref{sec:lattice} to~\ref{sec:two} prove the dual inequality for several families of lists and so
settle the functions $g$ whose active indices form such a list. For the other normalized functions
Sections~\ref{sec:segment} to~\ref{sec:main} prove $\sum_iC_i>\sum_iD_i$, which contradicts \eqref{eq:CD}.

\begin{lemma}[Two coordinates; Ky and Dang {\cite[(III.2.4)]{KDS}}]\label{lem:two}
Let $g\colon\{-1,1\}^n\to[-1,1]$ be increasing with $a_i=\widehat g(i)$, and let $i\ne j$. Then
$\E\abs{\partial_i\partial_jg}\le a_j$, and for every $t\ge0$
\[
 \E\bigl[\partial_ig\,(\cosh W_i(t)-1)\bigr]\ge(a_i-a_j)\Bigl(\sqrt{1+t^2a_j^2}-1\Bigr).
\]
\end{lemma}

\begin{proof}
Since $\partial_jg\ge0$, at every point
\[
 \abs{\partial_i\partial_jg}=\tfrac12\bigl|\partial_jg(x^{i\to1})-\partial_jg(x^{i\to-1})\bigr|
 \le\tfrac12\bigl(\partial_jg(x^{i\to1})+\partial_jg(x^{i\to-1})\bigr),
\]
and the mean of the right side is $a_j$. Let $\mu(x)$ be the smaller of the two values $\partial_ig(x^{j\to1})$, $\partial_ig(x^{j\to-1})$.
Then $0\le\mu\le\partial_ig$, the function $\mu$ depends neither on $x_i$ nor on $x_j$, and
$\partial_ig-\mu$ has mean $\E\abs{\partial_j\partial_ig}\le a_j$, so $\E\mu\ge a_i-a_j$. Write
$W_i=X_j\operatorname{arsinh}(t\,a_j)+W'$, where $W'$ does not involve $X_i$ and $X_j$. The mean of
$\cosh W_i$ over $X_j$ is $\cosh(\operatorname{arsinh}(t\,a_j))\cosh W'\ge\sqrt{1+t^2a_j^2}$. Hence
\[
 \E\bigl[\partial_ig\,(\cosh W_i-1)\bigr]\ge\E\bigl[\mu\,(\cosh W_i-1)\bigr]
 \ge\E\mu\,\Bigl(\sqrt{1+t^2a_j^2}-1\Bigr).
\]
\end{proof}

\subsection*{The dual inequality outside a range}

\begin{proposition}[Ky and Dang {\cite[Proposition~III.2.3]{KDS}}; the case of equality added]\label{prop:outside}
Let $l_1,\dots,l_m$ be a list of odd integers $l_i\ge3$, and let $R=\sum_i1/l_i$. If
\[
 R\ge1\qquad\text{or}\qquad R\le1-\frac2{\min_il_i},
\]
then \eqref{eq:dual} holds, and equality holds exactly if for some odd $l$ the list consists of $l$ entries
equal to $l$ or of $l-2$ entries equal to $l$. In particular \eqref{eq:dual} holds with the majority
condition.
\end{proposition}

\begin{proof}
Let $g$ be the sign of $\sum_iw_{l_i}x_i$ with the value $1$ where the sum is $0$. It is increasing, and
$a_i=\widehat g(i)\ge0$ with $\sum_iw_{l_i}a_i=\E\abs{\sum_iw_{l_i}X_i}$. Let $p_i=1/(l_iR)$, so that
$\sum_ip_i=1$ and $p_i+1/l_i=(1+R)\,p_i$. If $R\ge1$, then $p_i\le1/l_i$ for all $i$. If
$R\le1-2/\min_il_i$, then $l_iR\le l_i-2$ and $p_i\ge1/(l_i-2)$ for all $i$. In both cases \eqref{eq:chord}
gives $B(p_i)\le(1+R)\,p_i/w_{l_i}$. By \eqref{eq:pathineq} and \eqref{eq:amgm},
\[
 1\ge\sum_i\frac{p_i\,a_i}{B(p_i)}\ge\frac1{1+R}\sum_iw_{l_i}a_i
 =\frac1{1+R}\,\E\Bigl|\sum_iw_{l_i}X_i\Bigr| .
\]
If equality holds in \eqref{eq:dual}, then it holds in \eqref{eq:amgm}, and some $a_i$ is positive. So all
$p_i$ are equal to $1/m$, all $l_i$ are equal to one odd $l$, all $a_i$ are positive, and equality holds in
\eqref{eq:chord} for $p=1/m$. Hence $m=l$ or $m=l-2$. Conversely, for these two lists the left side of
\eqref{eq:dual} is $w_l\,m\,b_m$ by \eqref{eq:absmaj}, which is $2$ for $m=l$ and $2(l-1)/l$ for $m=l-2$ by
\eqref{eq:ratios}, and these are the values of the right side. In both lists all weights are equal and $m$ is
odd, so the majority condition holds.
\end{proof}

By Proposition~\ref{prop:outside} the dual inequality \eqref{eq:dual}, with the majority condition, needs a
proof only for the lists with
\begin{equation}\label{eq:budget}
 1-\frac2{\min_il_i}<\sum_i\frac1{l_i}<1 .
\end{equation}
Ky and Dang remark that a counterexample to the conjecture would give a list in this range
\cite[p.~223]{KDS}. We say that a list satisfies the \emph{strict budget} if \eqref{eq:budget} holds. The lists with equality in
Corollary~\ref{cor:dual} in which both values $m$ and $m+2$ occur satisfy the strict budget.

\section{Sums of signs near a lattice}\label{sec:lattice}

The estimates of this section are lower bounds for the mean squared distance of a sum of signs to the even
or the odd integers, the quantity that enters Lemma~\ref{lem:chain}. Lemmas~\ref{lem:pointwise}
and~\ref{lem:mod2} are elementary. The use of a polynomial in
$\cos(\pi y)$ as a lower bound for the squared distance of $y$ to the odd integers is due to Ky
\cite[Section~10, p.~30]{Ky}, who writes this squared distance as $(1-\frac1\pi\arccos z)^2$ with
$z=\cos(\pi y)$. The bound for $\delta_1$ in Lemma~\ref{lem:pointwise}\,(a) is the tangent of this function
at $z=0$. A lower bound with a quadratic and a quartic term for a sum of squared distances to a lattice is
used in \cite[p.~289]{KDS}. We did not find Lemma~\ref{lem:rows} in \cite{KD}, \cite{KDS} or \cite{Ky}. For a real number $y$ let
\[
 \delta_0(y)=\operatorname{dist}(y,2\mathbb Z),\qquad\delta_1(y)=\operatorname{dist}(y,2\mathbb Z+1),\qquad
 \delta_*(y)=\operatorname{dist}(y,\{-2,0,2\}).
\]
A \emph{sign sum} is a random variable $\sum_ic_i\varepsilon_i$ with finitely many real coefficients $c_i$
and independent signs $\varepsilon_i$ with mean $0$. A sign sum $Y$ is symmetric, and
\begin{equation}\label{eq:signsum}
\begin{gathered}
 \E Y^2=\sum_ic_i^2,\qquad\E Y^4=3\Bigl(\sum_ic_i^2\Bigr)^2-2\sum_ic_i^4\le3\,(\E Y^2)^2,\\
 \E\cos(\vartheta Y)=\prod_i\cos(\vartheta c_i)\quad(\vartheta\in\mathbb R).
\end{gathered}
\end{equation}
If $Y$ and $Y'$ are independent symmetric random variables with $\E Y^4\le3(\E Y^2)^2$ and
$\E Y'^4\le3(\E Y'^2)^2$, then $\E(Y+Y')^4=\E Y^4+6\,\E Y^2\,\E Y'^2+\E Y'^4\le3\,(\E(Y+Y')^2)^2$ and
$\E\cos(\vartheta(Y+Y'))=\E\cos(\vartheta Y)\,\E\cos(\vartheta Y')$.

\begin{lemma}[Pointwise bounds; for (a) see also Ky {\cite[Section~10]{Ky}}]\label{lem:pointwise}
\textup{(a)} For all real $y$,
\[
 \delta_0(y)^2\ge\frac14-\frac1\pi\cos(\pi y)\qquad\text{and}\qquad\delta_1(y)^2\ge\frac14+\frac1\pi\cos(\pi y).
\]

\textup{(b)} Let $0\le\eta\le\frac12$, $\abs x\le\eta$ and $z\in\mathbb R$. Then
\[
 (x+z)^2-\delta_0(x+z)^2\le\frac{27}{64\,(1-\eta)^3}\,z^4 .
\]
In particular $\delta_0(y)^2\ge y^2-\frac{27}{64}\,y^4$ and
$\operatorname{dist}(y,\mathbb Z)^2\ge y^2-\frac{27}{16}\,y^4$ for all real $y$.
\end{lemma}

\begin{proof}
(a) Both sides of the first inequality are even and have period $2$, so let $0\le y\le1$. Then
$\delta_0(y)=y$, and the derivative $2y-\sin(\pi y)$ of $y^2+\frac1\pi\cos(\pi y)$ is at most $0$ on
$[0,\frac12]$ and at least $0$ on $[\frac12,1]$, because the sine is concave on $[0,\pi]$. So the minimum is
the value $\frac14$ at $y=\frac12$. The second inequality is the first at $y+1$.

(b) Let $y=x+z$. If $\abs y\le1$ the left side is $0$. If $1<\abs y\le3$, then
\[
 y^2-\delta_0(y)^2=y^2-(\abs y-2)^2=4\,(\abs y-1)\le4\,(\abs z+\eta-1),
\]
and the maximum of $4(u+\eta-1)/u^4$ over $u>1-\eta$ is attained at $u=\frac43(1-\eta)$ and equals
$27/(64(1-\eta)^3)$. If $\abs y>3$, then $y^2-\delta_0(y)^2\le y^2$ and
$\abs z\ge\abs y-\eta$. The function $u^2/(u-\eta)^4$ decreases for $u>3$, so
$y^2\le9\,z^4/(3-\eta)^4$, and
\[
 \frac9{(3-\eta)^4}\le\frac{27}{64\,(1-\eta)^3}\qquad\text{because}\qquad
 64\,(1-\eta)^3\le64<3\,\bigl(\tfrac52\bigr)^4\le3\,(3-\eta)^4 .
\]
The case $x=\eta=0$ is the bound for $\delta_0$, and
$\operatorname{dist}(y,\mathbb Z)=\frac12\delta_0(2y)$ gives the last bound.
\end{proof}

\begin{lemma}[Reduction modulo $2$]\label{lem:mod2}
Let $Y=\sum_ic_i\varepsilon_i$ be a sign sum with $0\le c_i\le1$ for all $i$. Let $J$ be the number of the
$i$ with $c_i>\frac12$, and let $Y'=\sum_ic_i'\varepsilon_i$ with $c_i'=\min(c_i,1-c_i)$. Then for every real
$y_0$ and every random variable $Y''$ independent of the signs, the random variables
$\delta_0(y_0+Y+Y'')$ and $\delta_0(y_0+J+Y'+Y'')$ have the same distribution, and so have
$\delta_1(y_0+Y+Y'')$ and $\delta_1(y_0+J+Y'+Y'')$.
\end{lemma}

\begin{proof}
If $c_i>\frac12$, then $c_i\varepsilon_i=\varepsilon_i-(1-c_i)\varepsilon_i$, the number
$\varepsilon_i-1$ is $0$ or $-2$, and $-\varepsilon_i$ is again a sign with mean $0$. So
$Y-J-\sum_ic_i'\varepsilon_i'$ is an even integer, where $\varepsilon_i'=-\varepsilon_i$ if $c_i>\frac12$
and $\varepsilon_i'=\varepsilon_i$ otherwise. The functions $\delta_0$ and $\delta_1$ have period $2$.
\end{proof}

Put
\begin{equation}\label{eq:F}
 F(s)=\frac14-\frac1\pi\,e^{-\pi^2s/2}\qquad(s\ge0).
\end{equation}
The function $F$ is increasing and concave.

Section~\ref{sec:order} uses row 1 of the next lemma for $k\ge7$ and rows 2 and 3 for $k=5$.
Section~\ref{sec:half} uses row 2.

\begin{lemma}[Distance to the even integers]\label{lem:rows}
Let $Y=J+Y_0+Y_1$, where $J$ is an integer and $Y_0,Y_1$ are independent symmetric random variables with
\begin{equation}\label{eq:rowshyp}
 \abs{Y_0}\le\tfrac12,\qquad\E Y_0^4\le3\sigma_0^4,\qquad\E Y_1^4\le3\sigma_1^4,\qquad
 0\le\E\cos\bigl(\pi(Y_0+Y_1)\bigr)\le e^{-\pi^2s/2},
\end{equation}
where $\sigma_0^2=\E Y_0^2$, $\sigma_1^2=\E Y_1^2$ and $s=\sigma_0^2+\sigma_1^2$. Let $\theta$ be a real
number with $\theta\le\sigma_0^2+\frac12\sigma_1^2$, and suppose that one of the following three rows
holds.
\[
\begin{array}{c|c|c}
 & \text{bound for }\sigma_0^2 & \text{bound for }\theta\\\hline
 1 & \sigma_0^2\le0.068 & \theta\le1/6\\
 2 & \sigma_0^2\le0.063 & \theta\le0.182\\
 3 & \sigma_0^2=0 & \theta\le0.209
\end{array}
\]
Then $\E\,\delta_0(Y)^2\ge\theta$. If equality holds, then $\sigma_1=0$, $J$ is even and
$\theta=\sigma_0^2$.
\end{lemma}

The hypothesis \eqref{eq:rowshyp} holds if $Y_0$ and $Y_1$ are independent sign sums with all coefficients of
absolute value at most $\frac12$ and with $\abs{Y_0}\le\frac12$, by \eqref{eq:signsum} and the inequality
$0\le\cos u\le e^{-u^2/2}$ for $\abs u\le\frac\pi2$.

\begin{proof}
By Lemma~\ref{lem:pointwise}\,(a),
$\E\,\delta_0(Y)^2\ge\frac14-\frac1\pi(-1)^J\,\E\cos(\pi(Y_0+Y_1))$. If $J$ is odd this is at least
$\frac14$, which is more than $\theta$ in every row. Let $J$ be even. Then
$\delta_0(Y)=\delta_0(Y_0+Y_1)$ and
\begin{equation}\label{eq:rowsF}
 \E\,\delta_0(Y)^2\ge F(s) .
\end{equation}
Lemma~\ref{lem:pointwise}\,(b), with $x=0$ and $z=Y_0+Y_1$, and then with $x=Y_0$, $\eta=\frac12$ and
$z=Y_1$, gives with \eqref{eq:rowshyp} and the remark before Lemma~\ref{lem:pointwise}
\begin{equation}\label{eq:rowsloss}
 \E\,\delta_0(Y)^2\ge s-\tfrac{27}{64}\,\E(Y_0+Y_1)^4\ge s-\tfrac{81}{64}\,s^2,\qquad
 \E\,\delta_0(Y)^2\ge s-\tfrac{27}{8}\,\E Y_1^4\ge s-\tfrac{81}8\,\sigma_1^4 .
\end{equation}
We use the numerical inequalities
\begin{equation}\label{eq:rowsnum}
 F(0.300)>\tfrac16,\qquad F(0.313)>0.182,\qquad F(0.39)>0.195,\qquad F(0.418)>0.209 ,
\end{equation}
which are verified in Section~\ref{sec:checks}.

\emph{Rows 1 and 2.} Let $s_0=0.300$ in row 1 and $s_0=0.313$ in row 2. If $s\ge s_0$, then \eqref{eq:rowsF} and \eqref{eq:rowsnum} give
$\E\,\delta_0(Y)^2\ge F(s_0)>\theta$. If $\sigma_1^2\le0.045$, the second bound of \eqref{eq:rowsloss}
gives $\E\,\delta_0(Y)^2\ge\sigma_0^2+\sigma_1^2\,(1-\frac{81}8\sigma_1^2)\ge\sigma_0^2+\frac12\sigma_1^2\ge\theta$,
because $\frac{81}8\cdot0.045<\frac12$, and the middle inequality is strict unless $\sigma_1=0$. In the
remaining case $\sigma_0^2+0.045\le s\le s_0$, the first bound of \eqref{eq:rowsloss} gives the claim with
strict inequality if
\[
 \tfrac{81}{64}\,s^2<\tfrac12\,(s-\sigma_0^2),
\]
since then $\E\,\delta_0(Y)^2>\frac12(s+\sigma_0^2)=\sigma_0^2+\frac12\sigma_1^2$. The difference of the two
sides is convex in $s$, so it suffices to check the endpoints. At $s=\sigma_0^2+0.045$ the inequality is
$\frac{81}{64}(\sigma_0^2+0.045)^2<0.0225$, which holds because
$\frac{81}{64}(0.068+0.045)^2<0.0162$. At $s=s_0$ it holds because
$\frac{81}{64}(0.300)^2<0.1140<\frac12(0.300-0.068)$ and
$\frac{81}{64}(0.313)^2<0.1240<\frac12(0.313-0.063)$.

\emph{Row 3.} Here $s=\sigma_1^2$ and $\theta\le\frac12s$. If $s\ge0.418$, then
$\E\,\delta_0(Y)^2\ge F(0.418)>\theta$. On $[0.39,0.418]$ the concave function $F(s)-\frac12s$ is positive at
both endpoints by \eqref{eq:rowsnum}, so $\E\,\delta_0(Y)^2>\frac12s\ge\theta$. If $0<s<0.39$, the first bound
of \eqref{eq:rowsloss} gives $\E\,\delta_0(Y)^2\ge s\,(1-\frac{81}{64}s)>\frac12s$, because
$\frac{81}{64}\cdot0.39<\frac12$. If $s=0$, then $Y=J$, $\delta_0(Y)=0$ and $\theta\le0$.

In all rows, if equality holds then $J$ is even and $\sigma_1=0$. In that case
$\delta_0(Y)=\abs{Y_0}$, so $\E\,\delta_0(Y)^2=\sigma_0^2$.
\end{proof}

\section{A random chain of sign vectors}\label{sec:chain}

Ky and Dang use a random chain of sign vectors, in which the signs are changed one at a time in a random
order, and prove an inequality along it for equal weights
\cite[Sections~V.5.1 and~V.5.2, (V.5.4)]{KDS}. The
right side of (V.5.4) is $\frac12(D^2-\iota)$ for an integer $D$ of the parity of $\iota$, and the largest value
of $yD-\frac12(D^2-\iota)$ over these $D$ is the function $\frac12(y^2+\iota-\delta_\iota(y)^2)$ that appears in
Lemma~\ref{lem:chain}, with $\iota\in\{0,1\}$ as defined below.
Lemma~\ref{lem:chain} extends their inequality to unequal weights $1+h_i$ and to a sum to which an
independent real random variable is added.

Let $m\ge1$, let $h_1,\dots,h_m\ge0$, and put $\Lambda=\sum_{i=1}^mh_i$. Let $\iota=0$ if $m$ is odd and
$\iota=1$ if $m$ is even. A \emph{balanced arrangement} is a vector
$\varsigma\in\{-1,0,1\}^m$ with $\lfloor m/2\rfloor$ entries equal to $1$, as many equal to $-1$, and,
if $m$ is odd, one entry equal to $0$. Let $\varsigma$ be uniformly distributed over the balanced
arrangements, and put
\begin{equation}\label{eq:U}
 U=\sum_{i=1}^mh_i\,\varsigma_i .
\end{equation}

\begin{lemma}[Random chain; extends Ky and Dang {\cite[(V.5.4)]{KDS}}]\label{lem:chain}
Let $Z$ be a real random variable with $\E Z^2<\infty$, and let $X_1,\dots,X_m$, $\varsigma$ and $Z$ be
independent. Then
\[
 \E\Bigl|\sum_{i=1}^m(1+h_i)X_i+Z\Bigr|\le b_{m+\iota}\,(m+\Lambda)
 +\frac{b_{m+2-\iota}}2\;\E\bigl[(U+Z)^2+\iota-\delta_\iota(U+Z)^2\bigr].
\]
\end{lemma}

For odd $m$ the two coefficients are $b_m$ and $b_{m+2}$, and for even $m$ both are $b_{m+1}$.

\begin{proof}
Put the positions $1,\dots,m$ in a uniformly random order, independent of $Z$. For $0\le q\le m$ let
$x^{(q)}\in\{-1,1\}^m$ have the value $1$ at the first $q$ positions in this order and $-1$ at the
others, and give $x^{(q)}$ the weight $\binom mq2^{-m}$. A point chosen among $x^{(0)},\dots,x^{(m)}$ with
these weights is uniformly distributed on $\{-1,1\}^m$. So, with
$S_q=\sum_i(1+h_i)\,x^{(q)}_i+Z$,
\begin{equation}\label{eq:chainavg}
 \E\Bigl|\sum_{i=1}^m(1+h_i)X_i+Z\Bigr|=\E\sum_{q=0}^m\binom mq2^{-m}\,\abs{S_q} .
\end{equation}
Let $\eta_q\in\{-1,0,1\}$ be the sign of $2q-m$, which is the sign of the sum of the entries of
$x^{(q)}$. Then $\abs{S_q}=\eta_qS_q+e_q$ with $e_q=2\max(0,-\eta_qS_q)$ if $\eta_q\ne0$ and
$e_q=\abs{S_q}$ if $\eta_q=0$. The part of \eqref{eq:chainavg} with $\eta_qS_q$ is
\begin{multline*}
 \E\Bigl[\operatorname{sign}(X_1+\dots+X_m)\Bigl(\sum_i(1+h_i)X_i+Z\Bigr)\Bigr]\\
 =(m+\Lambda)\,\E\bigl[X_1\operatorname{sign}(X_1+\dots+X_m)\bigr]=(m+\Lambda)\,b_{m+\iota},
\end{multline*}
where $\operatorname{sign}(0)=0$. Here the variable $Z$ is independent of the signs, and the sign of their
sum has mean $0$. The mean of $X_1\operatorname{sign}(X_1+\dots+X_m)$ is $b_m$ for odd $m$, and for even $m$
it is
\[
 \tfrac12\Pr\{\abs{X_2+\dots+X_m}=1\}=b_{m+1} .
\]

It remains to bound $\sum_q\binom mq2^{-m}e_q$ for a fixed order of the positions and a fixed value of
$Z$. All weights $\binom mq2^{-m}$ are at most $b_{m+2-\iota}$, the value of the largest binomial weight.

\emph{Odd $m$.} Let $i_*$ be the position that changes between $x^{((m-1)/2)}$ and $x^{((m+1)/2)}$, and
let $y$ be the value of $\sum_i(1+h_i)x_i+Z$ at the point that has $0$ at the position $i_*$ and agrees
with these two vectors elsewhere. Then $y=\sum_ih_i\varsigma_i+Z$, where $\varsigma$ is the balanced
arrangement with $0$ at $i_*$ and $1$ at the first $(m-1)/2$ positions of the order. For
$q=(m+1)/2+r$ with $r\ge0$ we have $\eta_q=1$ and $S_q\ge y+1+2r$, because the position $i_*$ contributes
$1+h_{i_*}\ge1$ and each further change from $-1$ to $1$ adds at least $2$. For $q=(m-1)/2-r$ we have
$\eta_q=-1$ and $S_q\le y-1-2r$. So $e_q\le2\,(\abs y-1-2r)_+$ in both cases, and for a given $y$ only one
of the two sides contributes. Hence
\[
 \sum_q\binom mq2^{-m}e_q\le2\,b_{m+2}\sum_{r\ge0}(\abs y-1-2r)_+=\frac{b_{m+2}}2\bigl(y^2-\delta_0(y)^2\bigr).
\]
For the last identity write $\abs y=2n_0+\rho$ with an integer $n_0\ge0$ and $0\le\rho<2$. The sum is
$n_0^2+n_0\rho+(\rho-1)_+$, and $y^2-\delta_0(y)^2$ is $4n_0^2+4n_0\rho$ if $\rho\le1$ and
$4n_0^2+4n_0\rho+4\rho-4$ if $\rho\ge1$.

\emph{Even $m$.} Let $y=S_{m/2}$. Then $y=\sum_ih_i\varsigma_i+Z$, where $\varsigma$ is the balanced
arrangement with $1$ at the first $m/2$ positions of the order. Here $e_{m/2}=\abs y$, and for
$q=m/2\pm r$ with $r\ge1$ we have $\eta_q=\pm1$ and $\pm S_q\ge\pm y+2r$, so $e_q\le2\,(\abs y-2r)_+$, again
on one side only. Hence
\[
 \sum_q\binom mq2^{-m}e_q\le b_{m+1}\Bigl(\abs y+2\sum_{r\ge1}(\abs y-2r)_+\Bigr)
 =\frac{b_{m+1}}2\bigl(y^2+1-\delta_1(y)^2\bigr),
\]
since with the same notation the bracket on the left is $2n_0^2+2n_0\rho+\rho$ and
$\delta_1(y)^2=(\rho-1)^2$.

In both cases the arrangement $\varsigma$ is uniformly distributed over the balanced arrangements when the
order is uniformly distributed, and it is independent of $Z$. Taking the mean over the order and over $Z$
proves the lemma.
\end{proof}

\begin{lemma}[Pairing; the device is that of Ky and Dang {\cite[p.~363]{KDS}}]\label{lem:pairing}
Let $m$ be odd. Choose a position $i_*\in\{1,\dots,m\}$ uniformly, choose uniformly a partition of the
other positions into pairs, and for each pair $\{i,i'\}$ choose independently and with probability
$\frac12$ each one of the two assignments $(\varsigma_i,\varsigma_{i'})=(1,-1)$, $(-1,1)$. Put
$\varsigma_{i_*}=0$. Then $\varsigma$ is uniformly distributed over the balanced arrangements. Given $i_*$
and the partition, the variable $U$ of \eqref{eq:U} is a sign sum with the coefficients
$\abs{h_i-h_{i'}}$, one for each pair $\{i,i'\}$.
\end{lemma}

\begin{proof}
The distribution of $\varsigma$ is invariant under permutations of the positions, and the balanced
arrangements form one orbit under these permutations. Given $i_*$ and the pairs,
$U=\sum_{\{i,i'\}}\pm(h_i-h_{i'})$ with independent signs.
\end{proof}

\section{Several large coefficients}\label{sec:order}

We did not find the results of this section in \cite{KD} or \cite{KDS}. In a list $l_1,\dots,l_m$ we call the numbers
$l_i$ the \emph{entries} and the numbers $i$ the \emph{positions}.

\begin{theorem}[Lists with $k-2$ entries at most $k$]\label{thm:orderdual}
Let $k\ge5$ be odd, and let $l_1,\dots,l_m$ be a list of odd integers $l_i\ge3$ of which at least $k-2$ are
at most $k$. Then the dual inequality \eqref{eq:dual} holds with the majority condition.
\end{theorem}

\begin{corollary}[Order statistics]\label{cor:order}
Let $g\colon\{-1,1\}^n\to[-1,1]$, and let $a_{(1)}\ge a_{(2)}\ge\cdots$ be the numbers $a_i$ in decreasing
order, continued by zeros. If $a_{(N)}\ge b_{N+2}$ for some odd $N\ge3$, then $\sum_iP(a_i)\le1$, and equality
holds only if $g$ is an odd majority.
\end{corollary}

\begin{proof}[Proof of Corollary~\ref{cor:order}]
Let $k=N+2$. Each of the $N$ largest numbers $a_i$ is at least $b_k$, so it has an active index at most
$k$. Choose such active indices for them and arbitrary active indices for the other positive $a_i$. By
Theorem~\ref{thm:orderdual} the resulting list satisfies \eqref{eq:dual} with the majority condition, and
Proposition~\ref{prop:dual} applies.
\end{proof}

For example, $\sum_iP(a_i)\le1$ whenever three of the numbers $a_i$ are at least $\frac38$, or five are at
least $\frac5{16}$.

\subsection*{Head and tail}
We now prove Theorem~\ref{thm:orderdual}. Let $k$ and the list $l_1,\dots,l_m$ be as in the theorem.
By Proposition~\ref{prop:outside} we may assume the strict budget \eqref{eq:budget}, so
$\sum_i1/l_i<1$. Let $N=k-2$. At most $N$ entries are less than $k$, since $N+1$ entries at most $k-2$
would give $\sum_i1/l_i\ge(k-1)/(k-2)$. Order the list so that $l_1\le\dots\le l_m$. In this section the
\emph{head} consists of the first $N$ positions and the \emph{tail} of the others. The head entries are at
most $k$, and the tail entries are at least $k$. Put
\begin{equation}\label{eq:headtail}
\begin{gathered}
 1+h_i=\frac{w_{l_i}}{w_k}\ \ (i\text{ in the head}),\qquad u_i=\frac{w_{l_i}}{w_k}\ \
 (i\text{ in the tail}),\\
 \Lambda=\sum_{\mathrm{head}}h_i,\qquad
 T=\sum_{\mathrm{tail}}\frac k{l_i},\qquad Z=\sum_{\mathrm{tail}}u_iX_i .
\end{gathered}
\end{equation}
Then $h_i\ge0$ and $0<u_i\le1$. Let $U$ be the variable \eqref{eq:U} for the $N$ numbers $h_i$ of the head,
independent of $Z$. Define the \emph{costs}
\begin{equation}\label{eq:costs}
 G_i=\frac k{l_i}-1-\frac{2(k-1)}{k-2}\,h_i\ \ (i\text{ in the head}),\qquad
 \gamma_i=u_i^2-\frac k{l_i}\ \ (i\text{ in the tail}).
\end{equation}

\begin{lemma}[Reduction to a distance inequality]\label{lem:orderreduce}
Under the strict budget, \eqref{eq:dual} holds if
\begin{equation}\label{eq:orderdist}
 \E\,\delta_0(U+Z)^2\ge\E U^2-\sum_{\mathrm{head}}G_i+\sum_{\mathrm{tail}}\gamma_i ,
\end{equation}
and if \eqref{eq:orderdist} is strict, then so is \eqref{eq:dual}. Moreover
\begin{equation}\label{eq:budget2}
 2\Lambda+T<2 .
\end{equation}
\end{lemma}

\begin{proof}
Divide \eqref{eq:dual} by $w_k$ and apply Lemma~\ref{lem:chain} with $m=N$ to the head. It suffices that
\[
 b_N\,(N+\Lambda)+\frac{b_k}2\,\E\bigl[(U+Z)^2-\delta_0(U+Z)^2\bigr]\le\frac1{w_k}\Bigl(1+\sum_i\frac1{l_i}\Bigr).
\]
Multiply by $2/b_k=k\,w_k$. By \eqref{eq:ratios}, $b_N/b_k=(k-1)/(k-2)$, and
$\E(U+Z)^2$ is the sum of $\E U^2$ and of the numbers $u_i^2$ of the tail. The inequality becomes
\[
 \frac{2(k-1)}{k-2}\,(k-2+\Lambda)+\E U^2+\sum_{\mathrm{tail}}u_i^2-\E\,\delta_0(U+Z)^2
 \le k+\sum_{\mathrm{head}}\frac k{l_i}+T,
\]
which is \eqref{eq:orderdist} after collecting terms, since $2(k-1)-k=k-2$ is the number of head positions.
For \eqref{eq:budget2}: by \eqref{eq:bj}, $(1+h_i)^2=(k/l_i)\,\alpha_{l_i}/\alpha_k\le k/l_i$, so
$2h_i\le(1+h_i)^2-1\le k/l_i-1$, and the strict budget gives
$\sum_{\mathrm{head}}(k/l_i-1)+T<k-(k-2)$.
\end{proof}

Large head costs make the right side of \eqref{eq:orderdist} smaller, and large tail costs make it larger.
The next two lemmas give lower
bounds for the head costs and upper bounds for the tail costs, in a form that can be compared with the
variance that the same entry contributes to $U+Z$ after the reduction modulo $2$ of Lemma~\ref{lem:mod2}.

\begin{lemma}[Head costs]\label{lem:headcost}
Let $k\ge5$ and $3\le l\le k$ be odd, $1+h=w_l/w_k$, and $G=k/l-1-2(k-1)h/(k-2)$. Then $G=0$ for $l=k$ and for $l=k-2$, where
$h=0$ and $h=1/(k-1)$ respectively. In general
\[
 G\ge h^2-\frac h{k-1},\qquad G\ge\tfrac12h^2\ \ (l\le k-4),\qquad G\ge h^2\ \ (h\ge\tfrac12).
\]
In particular $G\ge0$.
\end{lemma}

\begin{proof}
Let $x_l=w_l/w_k$ and $\Delta_l=k/l-x_l^2$, so that $G=h^2-2h/(k-2)+\Delta_l$ with $h=x_l-1$. By
\eqref{eq:ratios}, $x_{l-2}=x_l\,l/(l-1)$, and a direct computation gives
\[
 x_{l-2}-x_l=\frac{x_l}{l-1},\qquad\Delta_{l-2}=\frac l{l-2}\,\Delta_l+\frac{l\,x_l^2}{(l-2)(l-1)^2} .
\]
Since $\Delta_k=0$, all $\Delta_l$ with $l\le k$ are nonnegative, and when $l$ decreases by $2$ the increase of
$\Delta_l$ is at least $l\,x_l/((l-2)(l-1))\ge k/((k-2)(k-1))$ times the increase of $x_l$, because
$x_l\ge1$ and $l/((l-2)(l-1))$ decreases in $l$. So $\Delta_l\ge k\,h/((k-2)(k-1))$ and
$G\ge h^2-2h/(k-2)+k\,h/((k-2)(k-1))=h^2-h/(k-1)$. The values at $l=k$ and $l=k-2$ follow from
$x_{k-2}=k/(k-1)$. If $l\le k-4$, then $h\ge x_{k-4}-1=(2k-3)/((k-1)(k-3))\ge2/(k-1)$, so
$h/(k-1)\le\frac12h^2$.

Let $h\ge\frac12$. Then $k\ge7$, because for $k=5$ the only values of $h$ are $0$ and $w_3/w_5-1=\frac14$. By Lemma~\ref{lem:alpha} and
$k/l\ge x_l^2$,
\[
 \Delta_l=x_l^2\Bigl(\frac{\alpha_k}{\alpha_l}-1\Bigr)\ge\frac{x_l^2}{2k}\Bigl(\frac kl-1\Bigr)
 \ge\frac{x_l^2\,(x_l^2-1)}{2k}\ge\frac{2h}{k-2},
\]
where the last step is $x_l^2\,(x_l+1)\ge\frac94\cdot\frac52=\frac{45}8\ge\frac{4k}{k-2}$ for $k\ge7$. So
$G\ge h^2$.
\end{proof}

\begin{lemma}[Tail costs]\label{lem:tailcost}
Let $k\ge3$ be odd, $l=k+2r$ with an integer $r\ge0$, $u=w_l/w_k$ and $\gamma=u^2-k/l$. Then $\gamma=0$ for $r=0$,
$\gamma=(1-u)^2=1/(k+2)^2$ for $r=1$, and
\[
 0\le\gamma\le\Bigl(\frac1{\alpha_k}-1\Bigr)\frac kl,\qquad\gamma\le(1-\alpha_k)\,u^2,\qquad
 \gamma\le\frac{(1-u)^2}r\ \ (r\ge1).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:bj}, $u^2=(k/l)\,\alpha_l/\alpha_k$, and $\alpha_k\le\alpha_l<1$. This gives the first two
bounds. For $r=1$, $u=(k+1)/(k+2)$ and $\gamma=((k+1)^2-k(k+2))/(k+2)^2$, which is also the case $r=1$ of the
third bound, with equality. For the third bound write $u_r$, $\gamma_r$ for the values of $u$, $\gamma$ at $l=k+2r$, and
$\zeta_r=1-u_r$. We show $r\,\gamma_r\le\zeta_r^2$ by induction on $r\ge1$. Fix $r\ge1$, let $l=k+2r$ and
$\rho=1/(l+2)$. By \eqref{eq:ratios}, $u_{r+1}=u_r\,(1-\rho)$, so
\[
 \zeta_{r+1}=\zeta_r+u_r\rho,\qquad\gamma_{r+1}=u_r^2\,(1-\rho)^2-\frac kl\,(1-2\rho)
 =(1-2\rho)\,\gamma_r+u_r^2\rho^2 .
\]
With the induction hypothesis $\gamma_r\le\zeta_r^2/r$,
\[
 \zeta_{r+1}^2-(r+1)\,\gamma_{r+1}\ge(\zeta_r+u_r\rho)^2
 -(r+1)\Bigl(\frac{(1-2\rho)\,\zeta_r^2}r+u_r^2\rho^2\Bigr)
 =\frac1r\Bigl(2(r+1)\,\rho\,\zeta_r^2-(\zeta_r-r\,u_r\rho)^2\Bigr).
\]
So it suffices that $(\zeta_r-r\,u_r\rho)^2\le2(r+1)\,\rho\,\zeta_r^2$. Now
$\zeta_r\ge r\,u_r\rho$, because $\zeta_r=1-u_r$ is the sum of the $r$ decreases
$u_{r'}-u_{r'+1}=u_{r'}/(k+2r'+2)$, $0\le r'<r$, each of which is at least $u_r/(l+2)$. Also
$u_r\ge\sqrt{k/l}$ and $\zeta_r\le1-\sqrt{k/l}=(2r/l)/(1+\sqrt{k/l})$, so
\[
 \frac{r\,u_r\rho}{\zeta_r}\ge\frac{l\,\rho}2\sqrt{\frac kl}\Bigl(1+\sqrt{\frac kl}\Bigr)
 =\frac\rho2\bigl(\sqrt{k\,l}+k\bigr)\ge k\,\rho=1-2(r+1)\,\rho .
\]
Hence $0\le1-r\,u_r\rho/\zeta_r\le2(r+1)\,\rho<1$, and squaring gives the claim.
\end{proof}

\subsection*{The case $k\ge7$}
We prove \eqref{eq:orderdist} conditionally on the position $i_*$ and the pairs of
Lemma~\ref{lem:pairing}. Given
these, $U$ is a sign sum with the coefficients $d_e=\abs{h_i-h_{i'}}$ over the pairs $e=\{i,i'\}$, and the
right side of \eqref{eq:orderdist} becomes
\begin{equation}\label{eq:thetaorder}
 \theta=\sum_ed_e^2-\sum_{\mathrm{head}}G_i+\sum_{\mathrm{tail}}\gamma_i .
\end{equation}
Since $d_e^2\le h_i^2+h_{i'}^2$, Lemmas~\ref{lem:headcost},~\ref{lem:tailcost} and~\ref{lem:alpha} and
\eqref{eq:budget2} give
\begin{equation}\label{eq:thetasmall}
 \theta\le\frac\Lambda{k-1}+\Bigl(\frac1{\alpha_k}-1\Bigr)T\le\frac{\Lambda+T/2}{k-1}<\frac1{k-1}\le\frac16 .
\end{equation}
All coefficients $d_e$ and $u_i$ are at most $1$, by \eqref{eq:budget2}. By Lemma~\ref{lem:mod2},
$\delta_0(U+Z)$ has the distribution of $\delta_0(J+Y_0+Y_1)$, where $J$ is the number of the coefficients
$d_e$, $u_i$ that exceed $\frac12$, and $Y_0,Y_1$ are independent sign sums formed with the reduced
coefficients $\min(d_e,1-d_e)$, $\min(u_i,1-u_i)$ as follows.
\begin{itemize}
\item $Y_0$ contains the pairs $e$ with one entry $k-2$ and one entry $k$, with the coefficient $1/(k-1)$, and
the tail terms with $l_i=k+2$, with the reduced coefficient $1/(k+2)$.
\item $Y_1$ contains all other pairs and tail terms.
\end{itemize}
Let $\sigma_0^2=\E Y_0^2$ and $\sigma_1^2=\E Y_1^2$. We claim that $\theta\le\sigma_0^2+\frac12\sigma_1^2$. A
pair in $Y_0$ contributes $d_e^2$ to \eqref{eq:thetaorder}, since $G=0$ at the entries $k-2$ and $k$, and
$d_e^2$ is the variance of its term in $Y_0$. A pair $e=\{i,i'\}$ in $Y_1$ with $d_e>0$ and $h_i>h_{i'}$ has $l_i\le k-4$, because $l_i<l_{i'}\le k$ and the pairs with the entries $k-2$ and $k$ are in $Y_0$. If
$d_e\le\frac12$, it contributes at most $d_e^2-G_i\le d_e^2-\frac12h_i^2\le\frac12d_e^2$, because $G_{i'}\ge0$ and
$h_i\ge d_e$. If
$d_e>\frac12$, then $h_i>\frac12$ and it contributes at most $d_e^2-h_i^2\le0$. Pairs with $d_e=0$ and the
position $i_*$ contribute at most $0$. A tail term with $l_i=k+2$ contributes $\gamma_i=(1-u_i)^2$, its
variance in $Y_0$. A tail term in $Y_1$ with $u_i\le\frac12$ contributes
$\gamma_i\le(1-\alpha_k)\,u_i^2\le\frac12u_i^2$, because $\alpha_k\ge\alpha_3=8/(3\pi)>\frac12$, a tail term with $l_i\ge k+4$ and $u_i>\frac12$
contributes $\gamma_i\le\frac12(1-u_i)^2$, and a tail term with $l_i=k$ contributes $0$. This proves the
claim.

At most two tail terms have $l_i=k+2$, because $T<2<3k/(k+2)$. If there is at most one, then, with at most
$(k-3)/2$ pairs,
\[
 \abs{Y_0}\le\frac{k-3}{2(k-1)}+\frac1{k+2}<\frac12,\qquad
 \sigma_0^2\le\frac{k-3}{2(k-1)^2}+\frac1{(k+2)^2}\le\frac4{72}+\frac1{81}<0.068 .
\]
If there are two, then at most one head entry is $k-2$: two such entries would give
$\sum_{\mathrm{head}}k/l_i\ge k-2+4/(k-2)$ and leave $T<2-4/(k-2)<2k/(k+2)$. So
\[
 \abs{Y_0}\le\frac1{k-1}+\frac2{k+2}<\frac12,\qquad\sigma_0^2\le\frac1{(k-1)^2}+\frac2{(k+2)^2}<0.068 .
\]
The bounds for $\sigma_0^2$ decrease in $k$ and were evaluated at $k=7$. With \eqref{eq:thetasmall}, row 1 of
Lemma~\ref{lem:rows} applies and gives $\E[\delta_0(U+Z)^2\mid i_*,\text{pairs}]\ge\theta$. The mean over $i_*$
and the pairs is \eqref{eq:orderdist}.

\subsection*{The case $k=5$}
Here $N=3$, the head entries are $3$ or $5$, and $h_i=\frac14$ or $0$ accordingly, since
$w_3/w_5=\frac54$. At most two head entries are $3$, and $G_i=0$ for all head positions by
Lemma~\ref{lem:headcost}. If some $h_i$ is positive, then $U$ takes the values $0$, $\frac14$,
$-\frac14$ with probability $\frac13$ each, so
\[
 \E U^2=\tfrac1{24},\qquad\E U^4=\tfrac1{384}\le3\,(\E U^2)^2,\qquad
 0\le\E\cos(\pi U)=\tfrac13\bigl(1+\sqrt2\bigr)\le e^{-\pi^2/48},
\]
the last inequality being verified in Section~\ref{sec:checks}. Otherwise $U=0$. Reduce the tail terms as
before, let $Y_0$ be the sum of $U$ and of the reduced tail terms with $l_i=7$, with the coefficients
$\frac17$, and let $Y_1$ contain the other tail terms. By the remark before Lemma~\ref{lem:pointwise}, the inequality $0\le\cos u\le e^{-u^2/2}$ for
$\abs u\le\frac\pi2$ applied to the reduced coefficients, and the last display,
the hypothesis \eqref{eq:rowshyp} holds once $\abs{Y_0}\le\frac12$, and as above
$\theta=\E U^2+\sum_{\mathrm{tail}}\gamma_i\le\sigma_0^2+\frac12\sigma_1^2$. Let
$\alpha_5'=\frac{45\pi}{128}-1<0.1045$ be as in \eqref{eq:alphaprime}.

If $U$ is not identically $0$, some head entry is $3$, so $T<5-\frac53-2=\frac43<\frac{10}7$ and at most one tail term has
$l_i=7$. Then
\[
 \abs{Y_0}\le\tfrac14+\tfrac17,\qquad\sigma_0^2\le\tfrac1{24}+\tfrac1{49}<0.063,\qquad
 \theta\le\tfrac1{24}+\tfrac43\,\alpha_5'<0.182 .
\]
If $U$ is identically $0$ and some tail term has $l_i=7$, there are at most two such terms, and counting one of them with its
exact cost $\frac1{49}$,
\[
 \abs{Y_0}\le\tfrac27,\qquad\sigma_0^2\le\tfrac2{49}<0.063,\qquad
 \theta\le\tfrac1{49}+\alpha_5'\bigl(2-\tfrac57\bigr)<0.182 .
\]
In both cases row 2 of Lemma~\ref{lem:rows} applies. In the remaining case $Y_0=0$, and
$\theta\le\alpha_5'T$, which is less than $2\alpha_5'<0.209$. So row 3 applies. This proves
\eqref{eq:orderdist} for $k=5$.

\subsection*{Equality}
Suppose that equality holds in \eqref{eq:dual} under the strict budget. Then it holds in
\eqref{eq:orderdist}, and for $k\ge7$ it holds in the conditional inequality for every choice of $i_*$ and
of the pairs. By Lemma~\ref{lem:rows}, in each application $\sigma_1=0$, $J$ is even and
$\theta=\sigma_0^2$. So every tail term in $Y_1$ has reduced coefficient $0$, that is, $l_i=k$, and every tail
entry is $k$ or $k+2$. For $k\ge7$, the contributions to $\theta$ outside $Y_0$ are at most $0$ and must
vanish. Each head position is the position $i_*$ for some choice, so $G_i=0$ for every $i$ in the head. By
Lemma~\ref{lem:headcost} every head entry is then $k$ or $k-2$, as is the case for $k=5$. The coefficients $d_e$ are $0$ or $1/(k-1)$ and are not reduced, and
every tail term is reduced, so $J$ is the number of tail terms. It is even and less than $3$, because
$T<2<3k/(k+2)$.

If there is no tail term, the list has $N$ entries, and $\Lambda<1$ by \eqref{eq:budget2}. Then
\[
 \Bigl|\sum_ih_ix_i\Bigr|<1\le\Bigl|\sum_ix_i\Bigr|
\]
at every point $x$, so $\sum_i(1+h_i)x_i$ has the sign of $\sum_ix_i$. If there are two tail terms, the list
has $k$ entries and $T\ge2k/(k+2)$. Two head entries equal to $k-2$ would leave $T<2-4/(k-2)$, which is less
than $2k/(k+2)$. So at most one head entry is $k-2$, and the weights divided by $w_k$ differ from $1$ by at
most $1/(k-1)+2/(k+2)<1$ in total. Again the weighted sum has the sign of the sum of the signs. In both
cases the number of entries is odd, and Theorem~\ref{thm:orderdual} is proved.

\section{A coefficient of absolute value at least one half}\label{sec:half}

If the largest of the numbers $a_i$ is at least $\frac12$, the inequality $\sum_iP(a_i)\le1$ and its case of
equality are a theorem of Ky and Dang \cite[Theorem~III.10.1]{KDS}. Their proof bounds functions
$(\abs y-h)_+$ from above by a quadratic polynomial plus a sum of cosines and uses a computer verification
\cite[Section~III.10.2]{KDS}. This section gives another proof, through the dual inequality. It uses a
comparison of the same form, with $h=1$ and four cosines (Lemma~\ref{lem:trig}), and the estimates of
Sections~\ref{sec:lattice} and~\ref{sec:order}. After their theorem Ky and Dang remark that it suffices to
prove the dual inequality for lists without the entry $3$ \cite[p.~303]{KDS}. We did not find the statement
for lists in Proposition~\ref{prop:three} in \cite{KDS}. In Section~\ref{sec:main} only the statement for
$g$ is used, so the proof of Theorem~\ref{thm:main} can also be read with \cite[Theorem~III.10.1]{KDS} in
place of this section.

\begin{proposition}[Lists that contain the entry $3$; the statement for $g$ is Ky and Dang
{\cite[Theorem~III.10.1]{KDS}}]\label{prop:three}
Let $l_1,\dots,l_m$ be a list of odd integers $l_i\ge3$ in which some entry is $3$. Then the dual inequality
\eqref{eq:dual} holds with the majority condition. Consequently, if $g\colon\{-1,1\}^n\to[-1,1]$ has
$\max_ia_i\ge\frac12$, then $\sum_iP(a_i)\le1$, and equality holds only if $g$ is an odd majority.
\end{proposition}

The second statement follows from the first by Proposition~\ref{prop:dual}, since a number
$a_i\ge\frac12=b_3$ has the active index $3$.

\subsection*{Reduction to a bound for $\E\,\delta_*(Y)^2$}
By Proposition~\ref{prop:outside} we may assume the strict budget \eqref{eq:budget}, and by
Theorem~\ref{thm:orderdual} with $k=5$ we may assume that fewer than three entries are at most $5$. We show
that \eqref{eq:dual} is then strict. Remove one entry $3$ from the list, and for the remaining entries
$l_i$ put
\[
 u_i=\frac{w_{l_i}}{w_3},\qquad Y=\sum_iu_iX_i,\qquad s=\sum_iu_i^2,\qquad s_4=\sum_iu_i^4,\qquad
 T=\sum_i\frac3{l_i},\qquad\theta=s-T .
\]
Here $T<2$ by the strict budget, at most one of the remaining entries is at most $5$, and
$0<u_i\le1$. With an independent sign $X_0$ for the removed entry, and $w_3=\frac43$, the inequality
\eqref{eq:dual} reads
\[
 \E\abs{X_0+Y}\le\tfrac34\bigl(1+\tfrac13+\tfrac13T\bigr)=1+\tfrac14T .
\]
For all real $y$,
\[
 \tfrac12\bigl(\abs{1+y}+\abs{1-y}\bigr)=\max(1,\abs y)=1+(\abs y-1)_+\qquad\text{and}\qquad
 \delta_*(y)^2=y^2-4\,(\abs y-1)_+ .
\]
So the inequality is equivalent to
\begin{equation}\label{eq:halfgoal}
 \E\,\delta_*(Y)^2\ge\theta ,
\end{equation}
and we have to prove \eqref{eq:halfgoal} with strict inequality.

By \eqref{eq:bj}, $3/l_i=u_i^2\,\alpha_3/\alpha_{l_i}$ with $\alpha_3=8/(3\pi)$. By Lemma~\ref{lem:alpha},
$1/\alpha_{l_i}\ge1+1/(2l_i)$, and $1/l_i\ge\alpha_3u_i^2/3$ because $\alpha_{l_i}<1$. So
$1-\alpha_3/\alpha_{l_i}\le1-\alpha_3-\frac16\alpha_3^2u_i^2$, and since $1-\alpha_3<0.1512$ and
$\frac16\alpha_3^2>0.12$,
\begin{equation}\label{eq:halftheta}
\begin{gathered}
 \theta=\sum_iu_i^2\Bigl(1-\frac{\alpha_3}{\alpha_{l_i}}\Bigr)\le0.1512\,s-0.12\,s_4,\\
 s\le\frac T{\alpha_3}<\frac{3\pi}4<2.36,\qquad s=\theta+T<\theta+2 .
\end{gathered}
\end{equation}
Reduce $Y$ modulo $2$ by Lemma~\ref{lem:mod2}: $\delta_0(Y)$ has the distribution of
$\delta_0(J+Y_0+Y_1)$, where $J$ is the number of the $i$ with $u_i>\frac12$, $Y_0$ is the term with
$l_i=5$, if there is one, with the reduced coefficient
$1-\frac45=\frac15$, and $Y_1$ contains the other terms with the reduced coefficients
$\min(u_i,1-u_i)$. Let $\sigma_0^2=\E Y_0^2\le0.04$, $\sigma_1^2=\E Y_1^2$ and $v=\sigma_0^2+\sigma_1^2$. The
cost of a term is $\gamma_i=u_i^2-3/l_i$, as in Lemma~\ref{lem:tailcost} with $k=3$, and
$\theta=\sum_i\gamma_i$. That lemma gives $\gamma_i=\frac1{25}$ for $l_i=5$, $\gamma_i=0$ for $l_i=3$, and
for $l_i\ge9$ either $\gamma_i\le\frac13(1-u_i)^2$ or, if $u_i\le\frac12$,
$\gamma_i\le(1-\alpha_3)\,u_i^2$. For $l_i=7$, $u_i=\frac{24}{35}$ and
$(1-u_i)^2/\gamma_i=\frac{121}{51}>2.37$. Hence
\begin{equation}\label{eq:half237}
 \theta\le\sigma_0^2+\frac{\sigma_1^2}{2.37} .
\end{equation}
Since $\delta_*\ge\delta_0$, it suffices for \eqref{eq:halfgoal} to bound $\E\,\delta_0(Y)^2$ from below
when $\theta\le0.24$.

\subsection*{The case $\theta\le0.182$}
By \eqref{eq:half237}, row 2 of Lemma~\ref{lem:rows} applies and gives
$\E\,\delta_*(Y)^2\ge\E\,\delta_0(Y)^2\ge\theta$. If equality held, then $\sigma_1=0$ and $J$ would be even.
Then every remaining entry would be $3$ or $5$, so there would be at most one, and $J$, the number of
remaining entries, would be $0$. The list would consist of the single entry $3$, which does not satisfy the
strict budget.

\subsection*{The case $0.182\le\theta\le0.24$}
As in the proof of Lemma~\ref{lem:rows}, $\E\,\delta_0(Y)^2\ge F(v)$ if $J$ is even, and
$\E\,\delta_0(Y)^2\ge\frac14>\theta$ if $J$ is odd. By \eqref{eq:half237} and $\sigma_0^2\le0.04$,
\begin{equation}\label{eq:halfv1}
 v\ge0.04+2.37\,(\theta-0.04).
\end{equation}
Also $\min(u,1-u)^2\ge u^2-\frac{27}{16}u^4$ for $0\le u\le1$, by Lemma~\ref{lem:pointwise}\,(b), so
$v\ge s-\frac{27}{16}s_4$. By \eqref{eq:halftheta},
$s\ge(\theta+0.12\,s_4)/0.1512$ and
$0.12\,s_4\le0.1512\,(\theta+2)-\theta=0.3024-0.8488\,\theta$. Since $0.12/0.1512<\frac{27}{16}$,
\begin{equation}\label{eq:halfv2}
 v\ge\frac\theta{0.1512}-\Bigl(\frac{27}{16}-\frac{0.12}{0.1512}\Bigr)\frac{0.3024-0.8488\,\theta}{0.12} .
\end{equation}
The right sides of \eqref{eq:halfv1} and \eqref{eq:halfv2} are affine in $\theta$, and $F$ is increasing and
concave. So $F$ of each right side, minus $\theta$, is concave in $\theta$, and it suffices to check its sign
at the endpoints of an interval. At $\theta=0.182$ and $\theta=0.21$ the value of $F$ at the right side of
\eqref{eq:halfv1} exceeds $0.200$ and $0.214$. At $\theta=0.21$ and $\theta=0.24$ the value of $F$ at the
right side of \eqref{eq:halfv2} exceeds $0.217$ and $0.245$. These
four numerical inequalities are verified in Section~\ref{sec:checks}. Hence $\E\,\delta_0(Y)^2>\theta$.

\subsection*{A trigonometric lower bound}
For larger $\theta$ we bound $\delta_*(y)^2$ from below by a quadratic polynomial plus a combination of
the functions $\cos(j\omega y)$, $1\le j\le4$. The mean of each $\cos(j\omega Y)$ is a product.

\begin{lemma}[A bound of the form used by Ky and Dang {\cite[Section~III.10.2]{KDS}}]\label{lem:trig}
Let $\omega=\frac{3\pi}{10}$. For all real $y$,
\[
 \delta_*(y)^2\ge-1.108+0.4\,y^2+1.54\cos(\omega y)-0.194\cos(2\omega y)-0.23\cos(3\omega y)
 -0.098\cos(4\omega y).
\]
\end{lemma}

\begin{proof}
Both sides are even, so let $y\ge0$. Put $x=y$ if $y\le1$ and $x=y-\frac{10}3$ if $y>1$. For $y\le1$,
$\delta_*(y)^2-0.4\,y^2=0.6\,x^2$. For $y>1$, $\delta_*(y)^2=(y-2)^2$ and
$\delta_*(y)^2-0.4\,y^2=0.6\,x^2-\frac83$. Let $\zeta=\sin^2(\omega x/2)$. Since
$\arcsin\abs{\sin u}\le\abs u$,
\[
 0.6\,x^2\ge\frac{80}{3\pi^2}\arcsin^2\sqrt\zeta
 =\frac{40}{3\pi^2}\sum_{j\ge1}\frac{(4\zeta)^j}{j^2\binom{2j}j} .
\]
The series is that of $\arcsin^2$: the function $\lambda(v)=\arcsin^2v$ satisfies
$(1-v^2)\lambda''-v\lambda'=2$, which determines its coefficients. With $\pi<\frac{355}{113}$ the first seven coefficients of the series in
$\zeta$ on the right are at least $2.7$, $0.900$, $0.480$, $0.308$, $0.219$, $0.166$, $0.131$, and all
coefficients are positive.

Since $\frac{10}3\omega=\pi$, we have $\cos(j\omega y)=(\pm1)^j\cos(j\omega x)$ with the sign $+$ for
$y\le1$ and $-$ for $y>1$, and $\cos(\omega x)=1-2\zeta$. We express the cosines of the multiples by
$\cos2u=2\cos^2u-1$, $\cos3u=4\cos^3u-3\cos u$ and $\cos4u=8\cos^4u-8\cos^2u+1$, and we keep one term of
the series for $y\le1$ and seven terms for $y>1$. Then the left side of the lemma minus the right
side is at least $p_0(\zeta)$ for $y\le1$ and at least $q_0(\zeta)$ for $y>1$, where
\begin{align*}
 p_0(\zeta)&=0.09-3.048\,\zeta+28.272\,\zeta^2-32.448\,\zeta^3+12.544\,\zeta^4,\\
 q_0(\zeta)&=0.043333-0.928\,\zeta+7.092\,\zeta^2-17.248\,\zeta^3+12.852\,\zeta^4\\
 &\qquad+0.219\,\zeta^5+0.166\,\zeta^6+0.131\,\zeta^7 .
\end{align*}
For $y\le1$ we have $\abs{\omega x/2}\le\frac{3\pi}{20}$ and $\zeta\le\frac14$. On $[0,\frac14]$ the second
derivative of $p_0$,
\[
 p_0''(\zeta)=56.544-194.688\,\zeta+150.528\,\zeta^2,
\]
is decreasing and positive, and the tangent of $p_0$ at $\zeta=0.06$ is positive on this interval. So
$p_0>0$ there.

For $y>1$ the number $\zeta$ can be any point of $[0,1]$. The coefficients of $q_0'$ have the signs
$-,+,-,+,+,+,+$, so by Descartes' rule $q_0'$ has at most three positive zeros. Its values at $0.09$,
$0.10$, $0.55$, $0.57$ have the signs $-,+,-,+$, so it has exactly three, one in each of the intervals
$(0.09,0.10)$, $(0.10,0.55)$, $(0.55,0.57)$. Hence $q_0$ has local minima in the first and the third of
these intervals and no other local minimum on $(0,\infty)$. On $[0.09,0.10]$ and on $[0.55,0.57]$ the second derivative of
$q_0$ is positive: its only negative term, $-103.488\,\zeta$, evaluated at the right endpoint, is
outweighed by the other terms evaluated at the left endpoint. So $q_0$ lies above its tangents at $0.095$
and at $0.56$ on these two intervals, and these tangents are positive there. Hence $q_0>0$ on
$[0,\infty)$. The expansion that gives $p_0$ and $q_0$ and the numerical statements about them are
verified in Section~\ref{sec:checks}.
\end{proof}

\subsection*{The case $\theta>0.24$}
By \eqref{eq:halftheta}, $0.12\,s_4<0.3024-0.8488\cdot0.24$, so $s_4<0.823$. Then no remaining
entry is $3$, all $u_i\le w_5/w_3=0.8$, and by \eqref{eq:halftheta} again
\begin{equation}\label{eq:halfs}
 1.58+0.79\,s_4<\frac{0.24+0.12\,s_4}{0.1512}<s<2.36 .
\end{equation}
We bound the four means $\E\cos(j\omega Y)=\prod_i\cos(j\omega u_i)$.

For $j=1$: for $0\le t\le0.8\,\omega$ we have $e^{-t^2/2}-\cos t\le\frac1{12}t^4$, by the alternating series of
the cosine up to degree six and of the exponential up to degree eight. So
$\cos(\omega u_i)\ge e^{-\omega^2u_i^2/2}\,(1-0.09\,u_i^4)$, because
$\frac1{12}\,\omega^4e^{(0.8\,\omega)^2/2}<0.09$. All factors are positive, and
$\prod_i(1-x_i)\ge1-\sum_ix_i$ for numbers $0\le x_i\le1$. So the product over $i$ gives, with
$\frac12\omega^2<0.445$,
\[
 \E\cos(\omega Y)\ge e^{-0.445\,s}\,(1-0.09\,s_4).
\]
For $j=2$: $2\omega u_i\le1.6\,\omega<\frac\pi2$, so
$0\le\E\cos(2\omega Y)\le e^{-2\omega^2s}\le e^{-1.77\,s}$.

For $j=3,4$: let $\varkappa=0.3\,j$, so that $j\omega=\pi\varkappa$. Since
$\abs{\cos(\pi x)}\le\exp(-\frac12\pi^2\operatorname{dist}(x,\mathbb Z)^2)$ for all real $x$ (this inequality is used
in \cite[p.~289]{KDS} and in \cite[p.~30]{Ky}; it follows from $\cos t\le e^{-t^2/2}$ on $[0,\frac\pi2]$ by periodicity) and $\operatorname{dist}(x,\mathbb Z)^2\ge x^2-\frac{27}{16}x^4$ by
Lemma~\ref{lem:pointwise}\,(b),
\[
 \abs{\E\cos(j\omega Y)}\le\exp\Bigl(-\tfrac12\,j^2\omega^2\bigl[s-\tfrac{27}{16}\varkappa^2s_4\bigr]\Bigr).
\]
For $j=3$ the bracket is at least $1.58-0.58\,s_4>1.58-0.58\cdot0.823$ by \eqref{eq:halfs}, and
$\frac92\omega^2>3.98$, so $0.23\,\abs{\E\cos(3\omega Y)}<0.003$. For $j=4$ the bracket is at least
$1.58-1.64\,s_4>0$ and $8\omega^2>7.10$, so
\[
 0.098\,\abs{\E\cos(4\omega Y)}<0.098\,\exp\bigl(-7.10\,(1.58-1.64\,s_4)\bigr)<
 \begin{cases}0.001&(s_4\le0.5),\\0.020&(0.5<s_4<0.823).\end{cases}
\]
Let
\[
 \Phi(s)=-1.108+0.2488\,s+1.54\,e^{-0.445\,s}-0.194\,e^{-1.77\,s}.
\]
Then $\Phi(s)>0.013$ for $1.58\le s\le2.36$: on this interval $\Phi''>0$, and $\Phi(2.2)>0.0139$,
$-0.002<\Phi'(2.2)<0$. By Lemma~\ref{lem:trig}, \eqref{eq:halftheta}, and
$1.54\cdot0.09\,e^{-0.445\cdot1.58}<0.069$,
\[
 \E\,\delta_*(Y)^2-\theta>\Phi(s)+(0.12-0.069)\,s_4-0.003-
 \begin{cases}0.001&(s_4\le0.5)\\0.020&(s_4>0.5)\end{cases}\;>0 .
\]
The numerical inequalities of this subsection are verified in Section~\ref{sec:checks}. This proves
\eqref{eq:halfgoal} with strict inequality in all cases, and Proposition~\ref{prop:three}.

\section{Lists with a small tail}\label{sec:two}

In Section~\ref{sec:main} the coefficients of a function $g$ that is not covered by
Sections~\ref{sec:order} and~\ref{sec:half} split into a head and a tail, and the tail has a small sum of
reciprocals $1/l_i$ and small weights. This section proves the dual inequality for the lists that arise
there when $k\le13$. In \eqref{eq:smallhyp} below, the first line excludes the lists that
Theorem~\ref{thm:orderdual} covers, and the numbers $M_k$ are the bounds for the tail that
Lemma~\ref{lem:separation} provides. We did not find the two theorems of this section in \cite{KD} or \cite{KDS}. In
each of them the words head and tail are defined anew.

\begin{theorem}[Two adjacent weights]\label{thm:two}
Let $k\ge5$ be odd and $L=k+2$. Let $l_1,\dots,l_m$ be a list of odd integers $l_i\ge k$. Call the positions
with $l_i\in\{k,L\}$ the head and the others the tail, and suppose that
\begin{equation}\label{eq:twohyp}
 \sum_{\mathrm{tail}}\frac1{l_i}\le\frac1k\qquad\text{and}\qquad w_{l_i}\le\tfrac35\,w_L\ \text{ for all tail
 entries.}
\end{equation}
Then the dual inequality \eqref{eq:dual} holds with the majority condition.
\end{theorem}

\begin{proof}
By Proposition~\ref{prop:outside} we may assume $1-2/k<R<1$, where $R=\sum_i1/l_i$. Let $q$ be the number
of head entries. If $q\ge k$, Theorem~\ref{thm:orderdual} applies with $L$ in place of $k$. If at least
$k-2$ entries are equal to $k$, it applies with $k$. If $q\le k-3$, then $R\le(k-3)/k+1/k$ by
\eqref{eq:twohyp}, which is excluded. So we may assume that $q\in\{k-2,k-1\}$ and that the number $\nu$ of
entries equal to $L$ is at least $1$. We show that \eqref{eq:dual} is then strict.

Put $c=1/(k+1)$, so that $w_k/w_L=1+c$ by \eqref{eq:ratios}. Divide \eqref{eq:dual} by $w_L$. The head has
$\nu$ weights $1$ and $q-\nu$ weights $1+c$. For the tail put
\[
 v_i=\frac{w_{l_i}}{w_L}\le\frac35,\qquad Z=\sum_{\mathrm{tail}}v_iX_i,\qquad
 T=\sum_{\mathrm{tail}}\frac L{l_i}\le\frac Lk,\qquad\sigma^2=\E Z^2 .
\]
Since $v_i^2=(L/l_i)\,\alpha_{l_i}/\alpha_L$ and $\alpha_L\le\alpha_{l_i}<1$, we have
$T\le\sigma^2\le(1+\alpha_L')\,T$ with $\alpha_L'$ as in \eqref{eq:alphaprime}. Apply
Lemma~\ref{lem:chain} to the head, with $h_i\in\{0,c\}$ and $\Lambda=(q-\nu)\,c$. As in that lemma,
$\iota=0$ if $q=k-2$ and $\iota=1$ if $q=k-1$. In both cases
$b_{q+2-\iota}=b_k$, and $b_{q+\iota}$ is $b_{k-2}$ or $b_k$. Multiply the bound of
Lemma~\ref{lem:chain} by $2/b_k$, and use $2/(b_kw_L)=kL/(k+1)=k+1-c$, $b_{k-2}/b_k=(k-1)/(k-2)$ and
$R=\nu/L+(q-\nu)/k+T/L$. The right side of \eqref{eq:dual}, multiplied by the same factor, is
\[
 (k+1-c)\,(1+R)=k+1-c+(1-c)\,\nu+(1+c)\,(q-\nu)+(1-c)\,T ,
\]
and $c\,(k+1)=1$. Comparing the two sides, we find that \eqref{eq:dual} follows from
\begin{equation}\label{eq:twodist}
 \E\,\delta_\iota(U+Z)^2\ge\theta,\qquad
 \theta=\E U^2+\sigma^2-(1-c)\,T-\begin{cases}2c\,\nu/q&(q=k-2),\\c&(q=k-1),\end{cases}
\end{equation}
strictly if \eqref{eq:twodist} is strict. Here $U=c\sum_{i:\,h_i=c}\varsigma_i$ is a sum of $q-\nu$
coordinates of a uniformly distributed balanced arrangement, so
\[
 \E U^2=\frac{c^2\,\nu\,(q-\nu)}q\ \ (q=k-2),\qquad\E U^2=\frac{c^2\,\nu\,(q-\nu)}{q-1}\ \ (q=k-1),
\]
by the formula for the variance of a sum of $q-\nu$ values drawn without replacement from $q$ values with
sum $0$.

\emph{Bounds for $\theta$.} For $k\ge7$, \eqref{eq:alphaprime} gives $\alpha_L'<1/(2(L-1))=\frac12c$, and
$\E U^2$ is less than $2c\,\nu/q$ and less than $c$ in the respective cases, because $c\,(q-\nu)<1$ and
$c\,q^2<4(q-1)$. So $\theta<(\alpha_L'+c)\,T\le\frac32c\,T\le\frac3{16}T$. For $k=5$ we have
$c=\frac16$, $\alpha_7'=\frac{1225\pi}{3584}-1<0.074$, and $\E U^2-2c\,\nu/q\le\frac1{54}-\frac19$ for
$q=3$, $\E U^2-c\le\frac1{27}-\frac16$ for $q=4$. Hence
\begin{equation}\label{eq:twotheta}
 \theta\le\bigl(0.074+\tfrac16\bigr)\,T-\tfrac5{54},\ \ T\le\tfrac75\quad(k=5);\qquad
 \theta\le\tfrac3{16}\,T,\ \ T\le\tfrac97\quad(k\ge7).
\end{equation}

\emph{The case $T\ge0.2$.} For $0\le v\le\frac35$ we have $\abs{\cos(\pi v)}\le e^{-3.2\,v^2}$: for
$v\le\frac12$ because $\cos u\le e^{-u^2/2}$ on $[0,\frac\pi2]$, and for $\frac12\le v\le\frac35$ because
$\abs{\cos(\pi v)}\le\abs{\cos\frac{3\pi}5}<0.31<e^{-3.2\cdot0.36}$. So
$\abs{\E\cos(\pi Z)}\le e^{-3.2\,\sigma^2}\le e^{-3.2\,T}$. Since $U$ and $Z$ are independent and symmetric,
$\E\cos(\pi(U+Z))=\E\cos(\pi U)\,\E\cos(\pi Z)$, as in Section~\ref{sec:lattice}. Hence
$\abs{\E\cos(\pi(U+Z))}\le e^{-3.2\,T}$, and by
Lemma~\ref{lem:pointwise}\,(a)
\begin{equation}\label{eq:twoF}
 \E\,\delta_\iota(U+Z)^2\ge\frac14-\frac1\pi\,e^{-3.2\,T} .
\end{equation}
The right side minus the bound of \eqref{eq:twotheta} is concave in $T$, so it suffices to compare the two
at the endpoints of the range of $T$. The right side of \eqref{eq:twoF} exceeds $0.082$, $0.246$ and
$0.244$ at $T=0.2$, $\frac75$, $\frac97$ (Section~\ref{sec:checks}). The bounds of \eqref{eq:twotheta} are
below these values, at $T=0.2$ and $\frac75$ for $k=5$ and at $T=0.2$ and $\frac97$ for $k\ge7$.

\emph{The case $T<0.2$.} Then $v_i^2\le\sigma^2\le(1+\alpha_L')\,T\le1.074\,T<\frac14$ for all tail positions, because $\alpha_L'\le\alpha_7'<0.074$, and
$\abs U\le\frac12c\,q<\frac12$. So $\cos(\pi U)\ge0$ and every factor $\cos(\pi v_i)$ of $\E\cos(\pi Z)$ is positive, and
$\E\cos(\pi(U+Z))=\E\cos(\pi U)\,\E\cos(\pi Z)\ge0$. If $q=k-1$, Lemma~\ref{lem:pointwise}\,(a) gives
$\E\,\delta_1(U+Z)^2\ge\frac14$, which is more than $\theta$ by \eqref{eq:twotheta}. Let $q=k-2$. Given the
position $i_*$ and the pairs of Lemma~\ref{lem:pairing}, $U+Z$ is a sign sum with a variance $\bar\sigma^2$,
where
\[
 T\le\bar\sigma^2\le1.074\,T+\frac{q-1}2\,c^2<0.2148+\frac1{32}<\frac14,
\]
because $(k-3)/(2(k+1)^2)\le\frac1{32}$. By Lemma~\ref{lem:pointwise}\,(b) and \eqref{eq:signsum}, the
conditional mean of $\delta_0(U+Z)^2$ is at least
$\bar\sigma^2-\frac{81}{64}\bar\sigma^4\ge(1-\frac{81}{256})\,T$. For $T>0$ this is more than both bounds of
\eqref{eq:twotheta}, and for $T=0$ the number $\theta$ is negative. So \eqref{eq:twodist} is strict in all
cases.
\end{proof}

\begin{theorem}[Entries up to $k+2$ and a small tail]\label{thm:smalltail}
Let $k\in\{5,7,9,11,13\}$ and $L=k+2$, and let $l_1,\dots,l_m$ be a list of odd integers $l_i\ge5$ such that
\begin{equation}\label{eq:smallhyp}
\begin{aligned}
 &\#\{i:\ l_i\le r\}\le r-3\quad\text{for all odd }r\text{ with }5\le r\le L,\\
 &w_{l_i}\le\tfrac35\,w_L\quad\text{for all }i\text{ with }l_i>L,\\
 &\sum_{i:\,l_i>L}\frac1{l_i}\le M_k,\qquad M_5=\tfrac15,\quad M_7=\tfrac{11}{100},\quad
 M_k=\tfrac3{k^2}\ \ (k=9,11,13).
\end{aligned}
\end{equation}
Then the dual inequality \eqref{eq:dual} holds with the majority condition.
\end{theorem}

\begin{proof}
For $k=5$ this is Theorem~\ref{thm:two}. Let $k\ge7$. Call the positions with $l_i\le L$ the head and the
others the tail, let $I$ be the list of the head entries in increasing order, and put
\[
 r_0=\sum_{l\in I}\frac1l,\qquad r_1=\sum_{\mathrm{tail}}\frac1{l_i}\le M_k .
\]
If the head is empty, then $\sum_i1/l_i=r_1\le\frac15\le1-2/\min_il_i$ and
Proposition~\ref{prop:outside} applies. By the same proposition we may assume the strict budget, which
implies
\begin{equation}\label{eq:headbudget}
 r_0<1,\qquad r_0+M_k>1-\frac2{\min I},\qquad r_1\le r_*:=\min(M_k,1-r_0).
\end{equation}
For $k=7$, if all head entries are in $\{5,7\}$, Theorem~\ref{thm:two} applies with $5$ in place of $k$,
because $w_9<w_7$ and $M_7<\frac15$, and if all head entries are in $\{7,9\}$, it applies with $k=7$,
because $M_7<\frac17$.

Let $Y$ be the sum of the head terms $w_{l_i}X_i$ and $Z$ the sum of the tail terms, so that
$\E Z^2<2\pi\,r_1$ by Lemma~\ref{lem:alpha} if the tail is not empty. List the values of
$\abs Y$ in increasing order. For an initial part $\mathcal S$ of this list, the empty one included, let
\[
 \mathsf p_{\mathcal S}=\Pr\{\abs Y\in\mathcal S\},\qquad
 e_{\mathcal S}=\E\bigl[\abs Y\,\mathbf 1\{\abs Y\notin\mathcal S\}\bigr].
\]
Since $Y$ is symmetric, for every real $z$
\[
 \E\abs{Y+z}=\E\max(\abs Y,\abs z)=\max_{\mathcal S}\bigl(e_{\mathcal S}+\mathsf p_{\mathcal S}\abs z\bigr)
 \le\max_{\mathcal S}\Bigl(e_{\mathcal S}+\frac{\pi\,\mathsf p_{\mathcal S}^2}{2\lambda}\Bigr)
 +\frac{\lambda\,z^2}{2\pi}
\]
for every $\lambda>0$, by the inequality between the arithmetic and geometric means. The first equality holds because $\frac12(\abs{y+z}+\abs{-y+z})=\max(\abs y,\abs z)$. For the second,
$e_{\mathcal S}+\mathsf p_{\mathcal S}\abs z$ is the mean of the random variable that equals $\abs z$ if
$\abs Y$ lies in $\mathcal S$ and $\abs Y$ otherwise. This variable is at most $\max(\abs Y,\abs z)$, and it
is equal to it if $\mathcal S$ consists of the values of $\abs Y$ that are at most $\abs z$. With $z=Z$
this gives
$\E\abs{Y+Z}\le\max_{\mathcal S}(\dots)+\lambda\,r_1$, and the right side of \eqref{eq:dual} is
$1+r_0+r_1$. If $\lambda\ge1$, then $(\lambda-1)\,r_1\le(\lambda-1)\,r_*$ by \eqref{eq:headbudget}. So
\eqref{eq:dual} holds strictly if, for some $\lambda\ge1$,
\begin{equation}\label{eq:lambda}
 \max_{\mathcal S}\Bigl(e_{\mathcal S}+\frac{\pi\,\mathsf p_{\mathcal S}^2}{2\lambda}\Bigr)
 +(\lambda-1)\,r_*<1+r_0 .
\end{equation}
The condition \eqref{eq:lambda} involves only the list $I$. Section~\ref{sec:checks} describes a
verification in exact arithmetic for $k\in\{7,9,11,13\}$. It covers the nondecreasing lists $I$ of at most
$k-1$ odd integers between $5$ and $L$ that satisfy the first line of \eqref{eq:smallhyp} and
\eqref{eq:headbudget}. For $k=7$ the lists contained in $\{5,7\}$ or in $\{7,9\}$ and the list
$(5,7,7,7,9)$ are left out. For each list that is covered there is an integer $i$ with $0\le i\le25$ such
that \eqref{eq:lambda} holds for $\lambda=1+i/128$, with $\frac{355}{113}$ in place of $\pi$. There are
$19$, $168$, $825$ and $3593$ such lists for $k=7,9,11,13$.

It remains to treat $k=7$ and $I=(5,7,7,7,9)$. For this list no $\lambda\ge1$ satisfies
\eqref{eq:lambda} (Section~\ref{sec:checks}), and we use another argument. Divide by
$w_9$ and apply Lemma~\ref{lem:chain} with $m=5$~and
\[
 (h_i)=\bigl(\tfrac5{16},\tfrac18,\tfrac18,\tfrac18,0\bigr),\qquad\Lambda=\tfrac{11}{16},\qquad
 \E U^2=\sum_ih_i^2-\tfrac15\Lambda^2=\tfrac1{20},
\]
the variance being that of a sum over a uniformly distributed balanced arrangement. Let $Z'=Z/w_9$,
$\sigma^2=\E Z'^2$ and $T=9\,r_1\le0.99$. Multiplying the bound of Lemma~\ref{lem:chain} by
$2/b_7$, with $2b_5/b_7=\frac{12}5$, $2/(b_7w_9)=\frac{63}8$ and $1+r_0=\frac{548}{315}$, we find that
\eqref{eq:dual} follows, strictly, from the strict inequality
\[
 \E\,\delta_0(U+Z')^2>\sigma^2-\tfrac78\,T,
\]
because $\frac1{20}+\frac{12}5\,(5+\frac{11}{16})-\frac{63}8\cdot\frac{548}{315}=0$. Here
$T\le\sigma^2\le T/\alpha_9\le\frac{17}{16}T$, as in the proof of Theorem~\ref{thm:two}, so the right side
is at most $\frac3{16}T$. For $T\ge0.2$ the bound
\eqref{eq:twoF} holds as before, since the tail weights are at most $\frac35\,w_9$, and it exceeds
$\frac3{16}T$ on $[0.2,0.99]$ by concavity and the values at the endpoints. For $T<0.2$, given the position
$i_*$ and the pairs of Lemma~\ref{lem:pairing}, $U+Z'$ is a sign sum whose variance $\bar\sigma^2$ satisfies
$\sigma^2\le\bar\sigma^2\le1.074\,T+(\frac5{16})^2+(\frac18)^2<\frac13$, because at most one pair has a
difference larger than $\frac18$. So the conditional mean of $\delta_0(U+Z')^2$ is at least
$\bar\sigma^2-\frac{81}{64}\bar\sigma^4\ge\frac{37}{64}\bar\sigma^2$, and its mean is at least
$\frac{37}{64}(\sigma^2+\frac1{20})$, which is more than $\frac3{16}T$.
\end{proof}

\section{The loss on one segment}\label{sec:segment}

We return to the comparison of Ky and Dang from Section~\ref{sec:path}. By \eqref{eq:CD} the terms $C_i$ of the remainder
have to be compared with the terms $D_i$ of the loss. This section bounds $D_i$ from above. Of the bounds of
Lemma~\ref{lem:segment}, \eqref{eq:seg1} is used throughout, the first bound of \eqref{eq:seg2} in
Section~\ref{sec:divergence}, the second bound of \eqref{eq:seg2} in Sections~\ref{sec:divergence}
and~\ref{sec:main}, and \eqref{eq:seg3} in Section~\ref{sec:main}. For a number $a$ with $b_j\le a\le b_{j-2}$, where $j\ge5$ is odd, let
\begin{equation}\label{eq:segment}
\begin{gathered}
 p=P(a),\qquad D=p\Bigl(1-\frac a{B(p)}\Bigr),\\
 a=b_j\Bigl(1+\frac\xi{j-2}\Bigr),\qquad
 p=\frac1j\Bigl(1+\frac{2\xi}{j-2}\Bigr),\qquad0\le\xi\le1 .
\end{gathered}
\end{equation}
The two expressions with $\xi$ agree by \eqref{eq:Pline}, and $\xi$ is the position of $p$ between $1/j$ and
$1/(j-2)$: $p=(1-\xi)/j+\xi/(j-2)$, and likewise $a=(1-\xi)\,b_j+\xi\,b_{j-2}$. The number $D$ is the
quantity $D_i$ of \eqref{eq:Di} for $a=a_i$. Ky and Dang observe that the largest value of $D$ on the
segment is of the order $b_j^6$ \cite[p.~288]{KDS}. The next lemma gives explicit bounds.

\begin{lemma}[Bounds on a segment; \eqref{eq:seg2} uses Ky and Dang {\cite[Section~III.7.3]{KDS}}]\label{lem:segment}
With the notation \eqref{eq:segment}, let $\varpi=\xi/(j-2+\xi)$ and
\begin{equation}\label{eq:Edef}
 \mathcal E=\frac{p-j^{-1}}4-\frac{p^3-j^{-3}}{24}+\frac{p^5-j^{-5}}{20}-\frac{\varpi^2}2-\frac{\varpi^4}4 .
\end{equation}
Then
\begin{align}
 &\frac2\pi\,p<j\,b_j^2\,p\le a^2\le(j-2)\,b_{j-2}^2\,p\le\frac34\,p, \label{eq:seg1}\\
 &0\le D\le p\,\mathcal E,\qquad D\le\frac{p^3}8, \label{eq:seg2}\\
 &D\le\frac{p\,\xi\,(1-\xi)}{2\,(j-2+\xi)^2}\Bigl(1-\frac4{\pi\,j^2b_j^2}\Bigr)\le\frac p{8\,(j-1)(j-2)} .
 \label{eq:seg3}
\end{align}
\end{lemma}

The integral formula \eqref{eq:dint} in the proof, the inequality
$\tanh v\le v-\frac13v^3+\frac2{15}v^5$ with its proof, and the resulting bound for the right side of
\eqref{eq:dint} by a polynomial in $p$ are those of \cite[Section~III.7.3]{KDS}, where they are used for another
question. The monotonicity of $a^2/P(a)$ behind \eqref{eq:seg1} is used in \cite[Appendix~A]{KD}, and the bounds $P(a)\le\frac\pi2a^2$ and $j\,b_j^2\,P(a)\le a^2$ on the segment are in \cite[pp.~286 and~301]{KDS}. The
bounds $D\le p\,\mathcal E$ and $D\le\frac18p^3$ are derived from these here, and \eqref{eq:seg3} is proved
here.

\begin{proof}
We first prove \eqref{eq:seg1}. By \eqref{eq:segment}, $a=\frac12j\,b_j\,(p+1/j)$, so
$a^2/p=\frac14j^2b_j^2\,(p+1/j)^2/p$. The derivative of $(p+1/j)^2/p$ is $(p^2-j^{-2})/p^2\ge0$, so $a^2/p$
increases on the segment from $j\,b_j^2$ to $(j-2)\,b_{j-2}^2$. By Lemma~\ref{lem:alpha} the numbers
$l\,b_l^2=2/(\pi\alpha_l)$ decrease to $2/\pi$, and $3\,b_3^2=\frac34$.

\emph{An integral formula.} For real $r\ge1$ let $\mathsf b(r)=B(1/r)$, so that $\mathsf b(j)=b_j$ for odd $j$. The difference of the logarithmic derivatives
of the gamma function at $(r+1)/2$ and at $r/2$ is $2\int_0^\infty e^{-rt}/(1+e^{-t})\,dt$, so by
\eqref{eq:B}
\begin{equation}\label{eq:logder}
 -\frac{\mathsf b'(r)}{\mathsf b(r)}=\int_0^\infty\frac{e^{-rt}}{1+e^{-t}}\,dt
 =\frac1{2r}+\frac12\int_0^\infty e^{-rt}\tanh\frac t2\,dt .
\end{equation}
Integrating from $r=1/p$ to $r=j$ gives, for $1/j\le p\le1$,
\begin{equation}\label{eq:dint}
 \log\frac{B(p)}{\sqrt p}-\log\frac{b_j}{\sqrt{1/j}}
 =\frac12\int_0^\infty\bigl(e^{-t/p}-e^{-jt}\bigr)\,\frac{\tanh(t/2)}t\,dt .
\end{equation}

\emph{Proof of \eqref{eq:seg2}.} $D\ge0$ by \eqref{eq:Babove}. Since $1-1/x\le\log x$,
$1-a/B(p)\le\log(B(p)/a)$. By \eqref{eq:segment}, $j\,p=1+\frac{2\xi}{j-2}$ and
$a/b_j=1+\frac{\xi}{j-2}$, so
\[
 \log\frac{B(p)}a=\log\frac{B(p)}{\sqrt p}-\log\frac{b_j}{\sqrt{1/j}}
 +\frac12\log\frac{1+2\xi/(j-2)}{(1+\xi/(j-2))^2},
\]
and the last quotient is $1-\varpi^2$. Now $\frac12\log(1-\varpi^2)\le-\frac12\varpi^2-\frac14\varpi^4$. For
$v\ge0$ we have $\tanh v\ge v-\frac13v^3$ and $\tanh v\le v-\frac13v^3+\frac2{15}v^5$: the first because the
derivative $1-\tanh^2v$ is at least $1-v^2$, and the second because for $v\le\sqrt3$ this derivative is at
most $1-(v-\frac13v^3)^2\le1-v^2+\frac23v^4$, while for $v\ge\sqrt3$ the derivative of the polynomial is at
least $1$. With $\int_0^\infty e^{-t/p}t^{2m}\,dt=(2m)!\,p^{2m+1}$, the right side of \eqref{eq:dint} is at
most $\frac14(p-j^{-1})-\frac1{24}(p^3-j^{-3})+\frac1{20}(p^5-j^{-5})$. This proves $D\le p\,\mathcal E$. With
$\tanh v\le v$ only, the right side of \eqref{eq:dint} is at most $\frac14(p-j^{-1})$, and
$p-j^{-1}=p\cdot\frac{2\xi}{j-2+2\xi}\le2p\,\varpi$. So
$1-a/B(p)\le\frac12p\,\varpi-\frac12\varpi^2\le\frac18p^2$.

\emph{Proof of \eqref{eq:seg3}.} We first show that $(B^2)''(p)\ge2/\pi$ for $0<p\le\frac13$. Let
$f(r)=\mathsf b(r)^2$ and $u(r)=\int_0^\infty e^{-rt}\tanh(t/2)\,dt$, so that $-f'/f=1/r+u$ by
\eqref{eq:logder}. Differentiating $B(p)^2=f(1/p)$ twice gives
\[
 (B^2)''(p)=r^4f''(r)+2r^3f'(r)=r^4f(r)\,\bigl(u(r)^2-u'(r)\bigr),\qquad r=1/p .
\]
Since $\tanh v\ge v-\frac13v^3$, $-u'(r)=\int_0^\infty t\,e^{-rt}\tanh(t/2)\,dt\ge r^{-3}-r^{-5}$. The
functional equation of the gamma function gives $\mathsf b(r+2)=\mathsf b(r)\,r/(r+1)$, hence
$r\,f(r)=(r+2)\,f(r+2)\,\bigl(1+\frac1{r(r+2)}\bigr)$, and $x\,f(x)\to2/\pi$ as $x\to\infty$ by Stirling's
formula. So
\[
 \frac\pi2\,r\,f(r)=\prod_{m\ge0}\Bigl(1+\frac1{(r+2m)(r+2m+2)}\Bigr)\ge1+\frac1{2r},
\]
and for $r\ge3$
\[
 (B^2)''(p)\ge r\,f(r)\,\Bigl(1-\frac1{r^2}\Bigr)\ge\frac2\pi\Bigl(1+\frac1{2r}\Bigr)\Bigl(1-\frac1{r^2}\Bigr)
 \ge\frac2\pi .
\]
So $B(p)^2-p^2/\pi$ is convex on $(0,\frac13]$ and lies below its chord between $1/j$ and $1/(j-2)$:
\[
 B(p)^2\le(1-\xi)\,b_j^2+\xi\,b_{j-2}^2-\frac{\xi\,(1-\xi)}\pi\Bigl(\frac1{j-2}-\frac1j\Bigr)^2 .
\]
Since $a=(1-\xi)\,b_j+\xi\,b_{j-2}$ and $b_{j-2}-b_j=b_j/(j-2)$,
\[
 B(p)^2-a^2\le\frac{\xi\,(1-\xi)}{(j-2)^2}\Bigl(b_j^2-\frac4{\pi j^2}\Bigr).
\]
With $x=B(p)/a\ge1$ we have $1-1/x\le\frac12(x^2-1)$, because
$x^3-3x+2=(x-1)^2(x+2)\ge0$. So $D\le p\,(B(p)^2-a^2)/(2a^2)$, and
$a^2\,(j-2)^2=b_j^2\,(j-2+\xi)^2$ gives the first bound of \eqref{eq:seg3}. The maximum of
$\xi\,(1-\xi)/(j-2+\xi)^2$ over $0\le\xi\le1$ is attained at $\xi=(j-2)/(2j-3)$ and equals
$1/(4(j-1)(j-2))$.
\end{proof}

\section{A block of small coefficients}\label{sec:divergence}

The two-coordinate estimate of Ky and Dang (Lemma~\ref{lem:two}) bounds one term $C_i$ of the remainder
from below in terms of a single other coefficient $a_j<a_i$. The next theorem gives such a bound when
many coefficients are much smaller than $a_i$ and their squares have a sum that is not too small. Its proof
constructs a bounded vector field on the cube, with one component for each of the small coordinates, and
sums by parts.

A coefficient $a_j$ counts as small, relative to an odd number $k$, if $a_j\le\beta_k/k$. The number
$\tau_k$ is the least sum of squares of small coefficients for which the theorem gives a bound, and
$\kappa_k$ measures by how much $C_i$ then exceeds $D_i$. The values are chosen so that the inequality
\eqref{eq:blockcert} below holds and $\frac\pi2\tau_k<M_k$ for $k\le13$, with the numbers $M_k$ of
Theorem~\ref{thm:smalltail}. We did not find the results of this section in \cite{KD} or \cite{KDS}; the proof of
Lemma~\ref{lem:field} uses the bound $\E\abs{\partial_j\partial_ig}\le a_j$ from the proof of their
estimate for two coordinates.

For odd $k\ge5$ define the constants $\beta_k$, $\tau_k$, $\kappa_k$ by
\begin{equation}\label{eq:table}
\begin{array}{c|cccccc}
 k&5&7&9&11&13&\ge15\\\hline
 \beta_k&0.84&0.9&0.9&0.9&0.9&0.9\\
 \tau_k&0.127&0.049&0.020&0.011&0.0065&1/k^2\\
 \kappa_k&0.015&0.04&0.04&0.04&0.04&0.04
\end{array}
\end{equation}

\begin{theorem}[A block of small coefficients]\label{thm:block}
Let $g\colon\{-1,1\}^n\to[-1,1]$ be increasing with $a_j=\widehat g(j)\ge0$ and
$\sum_ja_j^2\le\frac34$. Let $i$ be a coordinate with $b_k\le a_i\le b_{k-2}$ for an odd $k\ge5$, and let
$p_i=P(a_i)$ and $D_i=p_i\,(1-a_i/B(p_i))$. If
\[
 \sum_{j\ne i:\ a_j\le\beta_k/k}a_j^2\ge\tau_k ,
\]
then $C_i>D_i+\kappa_k\,p_i^3$, where $C_i$ is defined by \eqref{eq:Ci}.
\end{theorem}

If $g$ is normalized and all $a_j$ are at most $\frac12$, then $\sum_ja_j^2\le\frac34\sum_jP(a_j)=\frac34$
by \eqref{eq:seg1}, so the hypothesis on $\sum_ja_j^2$ holds.

\subsection*{A bounded field}

\begin{lemma}[The inequality for the field]\label{lem:field}
Let $g$ be increasing with $a_j=\widehat g(j)$, let $i$ be a coordinate and $J$ a set of coordinates that
does not contain $i$. Let $z_j\ge0$ for $j\ne i$, $W=\sum_{j\ne i}z_jX_j$ and
$\sigma^2=\sum_{j\in J}z_j^2>0$. For every $h>0$, with $A_h=8h^2/(h^2+3)^2$,
\begin{equation}\label{eq:field}
 \E\bigl[\partial_ig\;W^2\bigr]\ge A_h\Bigl(a_i\,\sigma^2-\sigma\sum_{j\in J}z_j\,a_j
 \Bigl(\frac{2h}3+\frac{z_j^2}{h\,\sigma^2}\Bigr)\Bigr).
\end{equation}
The numbers $z_j$ with $j\notin J$ do not enter the right side.
\end{lemma}

\begin{proof}
Both sides are homogeneous of degree $2$ in $(z_j)$, so let $\sigma=1$. Put $r=3/h^2$, so that
$A_h=8r/(3(1+r)^2)$. The proof uses two functions $\phi$ and $\psi$ on the line. The function $\phi$
is a cubic polynomial on $[-h,h]$ and constant outside, and $\psi$ is a concave minorant of its derivative.
On $[-h,h]$ let
\[
 \phi(s)=A_h\Bigl(s-\frac{s^3}{3h^2}\Bigr),\qquad\psi(s)=A_h\Bigl(1-\frac{s^2}{h^2}\Bigr).
\]
Extend $\phi$ to $\mathbb R$ by the constants $\pm\frac23A_hh$, and extend $\psi$ by its tangent lines at
$\pm h$. Then $\phi$ is odd, $\psi$ is even and concave, $\psi\le\phi'$, and
\begin{equation}\label{eq:fieldineq}
 r\,s\,\phi(s)-\frac{(1+r)^2}4\,\phi(s)^2+\psi(s)\ge A_h\qquad(s\in\mathbb R).
\end{equation}
For $\abs s\le h$ put $d=1-s^2/(3h^2)\in[\frac23,1]$. Then $\phi=A_hs\,d$ and
$\psi=A_h(3d-2)$. Since $\frac14(1+r)^2A_h=\frac23r$ and $s^2/h^2=\frac13rs^2$, the left side of
\eqref{eq:fieldineq} minus $A_h$ is
\[
 \tfrac13A_h\,r\,s^2\,(2d-1)(1-d)\ge0 .
\]
For $s\ge h$ the left side is constant, hence equal to its value at $s=h$: there $\phi$ is constant, and
$r\,s\,\phi(s)+\psi(s)=2A_hs/h-2A_h(s-h)/h=2A_h$. By symmetry the same holds for $s\le-h$.

For $z>0$ and real $t$ let $\Phi_z(t)$ be the point nearest to $0$ in the interval
\[
 \bigl[\,\phi(t-z)+z\,\psi(t-z),\ \phi(t+z)-z\,\psi(t+z)\,\bigr].
\]
This interval is not empty: $\phi(t+z)-\phi(t-z)\ge\int_{t-z}^{t+z}\psi\ge z\,(\psi(t-z)+\psi(t+z))$,
because $\psi\le\phi'$ and $\psi$ is concave. We claim
\begin{equation}\label{eq:fieldbound}
 \abs{\Phi_z(t)}\le A_h\Bigl(\frac{2h}3+\frac{z^2}h\Bigr).
\end{equation}
Since $\phi$ is odd and $\psi$ is even, $\abs{\Phi_z(t)}\le\sup_{s\ge0}(\phi(s)+z\,\psi(s))$. For $s\ge h$,
$\phi(s)+z\,\psi(s)\le\frac23A_hh$. On $[0,h]$ the maximum $\mu(z)$ of $\phi+z\,\psi$ is attained at the
point $s_z$ with $1-s_z^2/h^2=2z\,s_z/h^2$, and $\mu'(z)=\psi(s_z)=2A_hz\,s_z/h^2\le2A_hz/h$. With
$\mu(0)=\frac23A_hh$ this gives \eqref{eq:fieldbound}.

Let $Y=\sum_{j\in J}z_jX_j$ and $s=W+(W-Y)/r$, so that $Y=(1+r)\,W-r\,s$. For $j\in J$ with $z_j>0$, the
number $s-z_jX_j$ does not depend on $X_j$. The bounded vector field of the proof has the component
$z_j\,\Phi_{z_j}(s-z_jX_j)$ in the direction $j\in J$. We bound the sum of the products of these components
with $X_j$, which plays the part of its divergence. By the
definition of $\Phi$, applied at $t=s-z_j$ when $X_j=1$ and at
$t=s+z_j$ when $X_j=-1$,
\[
 X_j\,\Phi_{z_j}(s-z_jX_j)\le X_j\,\phi(s)-z_j\,\psi(s) .
\]
Multiply by $z_j$ and sum over the $j\in J$ with $z_j>0$; the other $j\in J$ contribute nothing to $Y$ or to $\sigma$. With $\sigma=1$,
\[
 \sum_{j\in J}z_jX_j\,\Phi_{z_j}(s-z_jX_j)\le Y\phi(s)-\psi(s)
 =(1+r)\,W\phi(s)-r\,s\,\phi(s)-\psi(s)\le W^2-A_h ,
\]
where the last step uses $(1+r)\,W\phi\le W^2+\frac14(1+r)^2\phi^2$ and \eqref{eq:fieldineq}. Multiply by
$\partial_ig\ge0$ and take the mean. In the term that belongs to $j$ the factor $\Phi_{z_j}(s-z_jX_j)$ depends
neither on $X_i$ nor on $X_j$, so the mean over $X_j$ replaces $X_j\,\partial_ig$ by
$\partial_j\partial_ig$, and $\E\abs{\partial_j\partial_ig}\le a_j$ by Lemma~\ref{lem:two}. With
\eqref{eq:fieldbound},
\[
 \E\bigl[\partial_ig\,W^2\bigr]\ge A_h\,a_i-\sum_{j\in J}z_j\,a_j\,A_h\Bigl(\frac{2h}3+\frac{z_j^2}h\Bigr),
\]
which is \eqref{eq:field} for $\sigma=1$.
\end{proof}

\subsection*{Integration over the path}
Let $g$ and $i$ be as in Theorem~\ref{thm:block}, $a=a_i$, and let $J$ be a set of coordinates $j\ne i$
with $a_j\le\beta_*$ for $j\in J$, where $\beta_*>0$. Put $u^2=\sum_{j\in J}a_j^2$ and assume $u>0$.

\begin{lemma}[A lower bound for $C_i$]\label{lem:blockC}
Let $h>0$ with $2h\,u<3a$, and let $y=\frac43a^2$. Then
\begin{equation}\label{eq:blockC}
\begin{gathered}
 C_i\ge0.964\,A_h\,a\,Q(y)\Bigl[u^2\Bigl(a-\frac{2h\,u}3\Bigr)\Bigl(1-\frac{4\beta_*^2}3\Bigr)-\frac{u\,\beta_*^2}h\Bigr],\\
 Q(y)=\frac18\Bigl[\frac{9\,(1+7y)}{1+10y+15y^2}-1+3y\Bigr].
\end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:field} with $z_j=\operatorname{arsinh}(t\,a_j)$, so that $W=W_i(t)$. By the
Cauchy--Schwarz inequality, by $z_j\le t\,a_j\le t\beta_*$, and by
$\operatorname{arsinh}(v)^2\ge v^2-\frac13v^4$ for $v\ge0$,
\[
 \sum_{j\in J}z_ja_j\le\sigma u,\qquad\sum_{j\in J}z_j^3a_j\le t^2\beta_*^2\sigma u,\qquad
 \sigma^2\ge t^2u^2\Bigl(1-\frac{t^2\beta_*^2}3\Bigr).
\]
The bound for $\operatorname{arsinh}$ follows from $\operatorname{arsinh}v\ge v-\frac16v^3$, the integral
of $(1+v^2)^{-1/2}\ge1-\frac12v^2$, by squaring for $v\le\sqrt3$, and it is trivial for $v\ge\sqrt3$. So
\eqref{eq:field} and $a-\frac23hu>0$ give
\begin{equation}\label{eq:blockW}
 \E\bigl[\partial_ig\,W_i(t)^2\bigr]\ge A_h\,t^2\Bigl[u^2\Bigl(a-\frac{2hu}3\Bigr)\Bigl(1-\frac{t^2\beta_*^2}3\Bigr)
 -\frac{u\,\beta_*^2}h\Bigr].
\end{equation}
Since $(1+x)^{-1/2}\ge e^{-x/2}$ and $\sum_{j\ne i}a_j^2\le\frac34-a^2$,
\[
 \frac{H(t)}{1+t^2a^2}\ge e^{-3t^2/8}\,\frac{e^{t^2a^2/2}}{(1+t^2a^2)^{3/2}}\ge e^{-3t^2/8}\,f(t^2a^2),\qquad
 f(x)=\frac{1+x^2/8}{1+x} .
\]
The last step is $e^{x/2}\ge\sqrt{1+x}\,(1+\frac18x^2)$ for $x\ge0$, which holds because the logarithm of the
quotient has the derivative $x\,(x-2)^2/(2(1+x)(8+x^2))\ge0$. In \eqref{eq:Ci} use this lower bound, then
$\cosh v-1\ge\frac12v^2$, then \eqref{eq:blockW}:
\[
 C_i\ge A_h\,a\int_0^\infty\frac{t^2}2\,e^{-3t^2/8}\,f(t^2a^2)\,
 \Bigl[u^2\Bigl(a-\frac{2hu}3\Bigr)\Bigl(1-\frac{t^2\beta_*^2}3\Bigr)-\frac{u\,\beta_*^2}h\Bigr]\,dt .
\]
The measure $\frac12t^2e^{-3t^2/8}\,dt$ on $(0,\infty)$ has the total mass
$\sqrt{\pi/(8\,(3/4)^3)}>0.964$, and under the probability measure proportional to it the variable
$\mathsf Z=\frac34t^2$ has the chi-squared distribution with three degrees of freedom. So
$\E\mathsf Z=3$, $\E\mathsf Z^2=15$, $\E\mathsf Z^3=105$, and $t^2a^2=y\,\mathsf Z$,
$\frac13t^2\beta_*^2=\frac49\beta_*^2\mathsf Z$. We claim
\begin{equation}\label{eq:chi}
 \E f(y\mathsf Z)\ge Q(y),\qquad\E\bigl[\mathsf Z\,f(y\mathsf Z)\bigr]\le3\,\E f(y\mathsf Z)\qquad
 (0\le y\le\tfrac13).
\end{equation}
For the first, $8f(x)=x-1+9/(1+x)$, and by the Cauchy--Schwarz inequality with
$\mathsf q=1+10y-y\mathsf Z$,
\[
 \E\frac1{1+y\mathsf Z}\ge\frac{(\E\mathsf q)^2}{\E[(1+y\mathsf Z)\,\mathsf q^2]}
 =\frac{(1+7y)^2}{1+17y+85y^2+105y^3}=\frac{1+7y}{1+10y+15y^2} .
\]
For the second, an integration by parts for the chi-squared density gives
\[
 \E\bigl[(\mathsf Z-3)\,f(y\mathsf Z)\bigr]=2y\,\E\bigl[\mathsf Z\,f'(y\mathsf Z)\bigr].
\]
Here $8f'(x)=1-9/(1+x)^2$. By Jensen's inequality for the probability measure with density
$\frac13\mathsf Z$, under which $\mathsf Z$ has the mean $5$, we have
$\E[\mathsf Z/(1+y\mathsf Z)^2]\ge3/(1+5y)^2$. So
\[
 8\,\E\bigl[\mathsf Z\,f'(y\mathsf Z)\bigr]\le3-\frac{27}{(1+5y)^2}\le0\qquad(0\le y\le\tfrac25).
\]
Since $a\le\frac12$, we have $y\le\frac13$. By \eqref{eq:chi} and $a-\frac23hu>0$, the mean of $f(y\mathsf Z)$ times the bracket is at
least $\E f(y\mathsf Z)$ times the bracket of \eqref{eq:blockC}. Now
\begin{equation}\label{eq:Qlower}
 Q(y)=\frac{8+56y+15y^2+45y^3}{8\,(1+10y+15y^2)}\ge\frac1{1+3y}>0,
\end{equation}
because $(8+56y+15y^2+45y^3)(1+3y)\ge8\,(1+10y+15y^2)$. If the bracket of \eqref{eq:blockC} is positive,
\eqref{eq:blockC} follows from $\E f(y\mathsf Z)\ge Q(y)$. If it is not, \eqref{eq:blockC} holds because
$C_i\ge0$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:block}}
Let $\beta_*=\beta_k/k$ and $\tau=\tau_k$. Add coordinates $j\ne i$ with $a_j\le\beta_*$ to a set $J$ one at
a time
until $u^2=\sum_{j\in J}a_j^2$ is at least $\tau$ for the first time. Then
\begin{equation}\label{eq:urange}
 \tau\le u^2\le\tau+\beta_*^2 .
\end{equation}
Write $a=a_i$, $p=p_i$, $D=D_i$, and use the notation \eqref{eq:segment} with $j=k$.

\emph{The case $k\ge41$.} Take $h=\frac32$, so $A_h=\frac{32}{49}>0.65$. By \eqref{eq:seg1} and
\eqref{eq:urange}, $a^2\ge\frac2\pi p\ge\frac2{\pi k}$ and $u^2\le1.81/k^2$, so
\[
 \frac ua\le\sqrt{\frac{1.81\,\pi}{2k}}<0.264,\qquad
 \frac{\beta_*^2}{h\,u\,a}\le\frac{0.81}h\sqrt{\frac\pi{2k}}<0.106 ,
\]
using $u\ge1/k$ in the second bound. All bounds of this paragraph improve as $k$ increases, and the decimals
are their values at $k=41$, rounded in the safe direction. In particular $2hu<3a$. The bracket of \eqref{eq:blockC} is at least
$u^2a\,\bigl((1-0.264)(1-\frac43\beta_*^2)-0.106\bigr)>0.62\,u^2a$. Next,
$Q(y)\ge1/(1+3y)$ by \eqref{eq:Qlower}, and
$y=\frac43a^2\le p\le1/(k-2)$, so $Q(y)>0.92$. Finally
$a^2u^2\ge\frac2\pi\,p/k^2\ge0.636\cdot0.90\,p^3$, because $p\le1/(k-2)$ and
$(k-2)^2/k^2\ge0.90$. By Lemma~\ref{lem:blockC},
\[
 C_i>0.964\cdot0.65\cdot0.92\cdot0.62\cdot0.636\cdot0.90\;p^3>0.165\,p^3,
\]
and $D\le\frac18p^3$ by \eqref{eq:seg2}. So $C_i-D>0.04\,p^3$.

\emph{The case $5\le k\le39$.} Take
\begin{equation}\label{eq:htable}
\begin{array}{c|cccccc}
 k&5&7&9&11&13&15,\dots,39\\\hline
 h&0.925&1.1&1.3&1.4&1.475&1.525
\end{array}
\end{equation}
By \eqref{eq:seg2} and Lemma~\ref{lem:blockC} it suffices that for all $u$ in the range \eqref{eq:urange}
and all $\xi\in[0,1]$
\begin{equation}\label{eq:blockcert}
 2h\,u<3a\qquad\text{and}\qquad
 0.964\,A_h\,a\,Q(y)\Bigl[u^2\Bigl(a-\frac{2hu}3\Bigr)\Bigl(1-\frac{4\beta_*^2}3\Bigr)-\frac{u\,\beta_*^2}h\Bigr]
 >p\,\mathcal E+\kappa_k\,p^3 .
\end{equation}
The difference of the two sides of the second inequality, divided by $u$, is
\[
 c_0\,\Bigl[u\,\Bigl(a-\frac{2hu}3\Bigr)\Bigl(1-\frac{4\beta_*^2}3\Bigr)-\frac{\beta_*^2}h\Bigr]
 -\frac{p\,\mathcal E+\kappa_kp^3}u\qquad\text{with}\quad c_0=0.964\,A_h\,a\,Q(y)>0 .
\]
Here $1-\frac43\beta_*^2>0$, and $p\,\mathcal E\ge D\ge0$ by \eqref{eq:seg2}. Both terms are therefore concave functions
of $u>0$, and a concave function that is positive at the endpoints of an interval is positive on the interval.
Hence it suffices to prove \eqref{eq:blockcert} at the two endpoints of an interval of values of $u$ that
contains the range \eqref{eq:urange}, for all $\xi\in[0,1]$. After multiplication by a positive polynomial, the second inequality at a fixed $u$ says
that a polynomial in $\xi$ with rational coefficients is positive on $[0,1]$. Section~\ref{sec:checks}
describes the verification of this for the $18$ values of $k$ and the two endpoints.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:main}

The reduction and the comparison \eqref{eq:CD} used in this section are those of Ky and Dang from
Section~\ref{sec:path}. By Lemma~\ref{lem:reduction} it suffices to show that every normalized function
$g\colon\{-1,1\}^n\to[-1,1]$ is an odd majority; since all its coefficients are positive, it is then the
function $\operatorname{sign}(x_1+\dots+x_n)$. Let $g$ be normalized, $a_i=\widehat g(i)>0$,
$p_i=P(a_i)$, $\sum_ip_i=1$, and let $a_{(1)}\ge a_{(2)}\ge\cdots$ be the numbers $a_i$ in decreasing order,
continued by zeros. If $a_{(1)}\ge\frac12$, then $g$ is an odd majority by Proposition~\ref{prop:three}. If
$a_{(N)}\ge b_{N+2}$ for some odd $N\ge3$, then $g$ is an odd majority by Corollary~\ref{cor:order}. So we
assume from now on that
\begin{equation}\label{eq:standing}
 a_{(1)}<\tfrac12\qquad\text{and}\qquad a_{(N)}<b_{N+2}\ \text{ for all odd }N\ge3,
\end{equation}
and show that $g$ is an odd majority or that \eqref{eq:CD} is violated. The cases are the following, where
$k$ is the odd number defined after Lemma~\ref{lem:separation}.
\[
\renewcommand{\arraystretch}{1.25}
\begin{array}{ll}
\noalign{\vskip5pt}\hline
\text{case}&\text{settled by}\\
\hline
a_{(1)}\ge\frac12&\text{Proposition~\ref{prop:three}}\\
a_{(N)}\ge b_{N+2}\text{ for some odd }N\ge3&\text{Corollary~\ref{cor:order}}\\
\text{\eqref{eq:standing} and }k\le13&\text{Lemma~\ref{lem:separation} and Theorem~\ref{thm:smalltail}}\\
\text{\eqref{eq:standing} and }k\ge15&\text{Lemmas~\ref{lem:separation} and~\ref{lem:headentry};
contradiction with \eqref{eq:CD}}\\
\hline\noalign{\vskip5pt}
\end{array}
\]
For each coordinate $i$ let $l_i\ge5$ be the
odd integer with $b_{l_i}\le a_i<b_{l_i-2}$. It is an active index of $a_i$, and
\begin{equation}\label{eq:count}
 \#\{i:\ l_i\le r\}\le r-3\qquad(r\ge5\text{ odd}),
\end{equation}
because $r-2$ coordinates with $l_i\le r$ would give $a_{(r-2)}\ge b_r$. By \eqref{eq:seg1},
$\sum_ia_i^2\le\frac34$. The assumptions \eqref{eq:standing} and this notation are in force for the rest of
the section.

\subsection*{A second coefficient}
The next lemma integrates the estimate of Ky and Dang for two coordinates (Lemma~\ref{lem:two}) over the
path. They observe that for two coefficients of the order $b$ whose difference is of the order $b^3$ this
gives a contribution of the order $b^6$, the order of the loss on one segment \cite[p.~288]{KDS}. The
explicit bound is proved here. The first bound of \eqref{eq:second} is used only in the
computations of Section~\ref{sec:checks}, and the second in the proofs for large $k$ and $q$.

\begin{lemma}[Integrated form of the estimate of Ky and Dang for two coordinates]\label{lem:second}
Under the standing assumptions of this section, let $i\ne j$ with $0<a_j\le a_i$, and write $a=a_i$,
$z=a_j$. For $c\ge0$ let
\[
 \varrho(c)=\frac{1+7v}{1+10v+15v^2}\qquad\text{with}\quad v=\tfrac43c .
\]
Then
\begin{equation}\label{eq:second}
 C_i\ge0.964\,a\,(a-z)\,z^2\Bigl[\varrho(a^2)\,\varrho\Bigl(\frac{z^2}4\Bigr)
 +\frac{10\,(a^4+z^4)}{3\,(1+\frac{28}3a^2)(1+\frac73z^2)}\Bigr]
 \ge\frac{0.964\,a\,(a-z)\,z^2}{(1+4a^2)(1+z^2)} .
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:two} and $\sqrt{1+x}-1=x/(\sqrt{1+x}+1)\ge x/(2+\frac12x)$,
\[
 \E\bigl[\partial_ig\,(\cosh W_i(t)-1)\bigr]\ge(a-z)\Bigl(\sqrt{1+t^2z^2}-1\Bigr)
 \ge(a-z)\,\frac{t^2z^2}{2\,(1+\frac14t^2z^2)} .
\]
As in the proof of Lemma~\ref{lem:blockC}, $e^{x/2}/\sqrt{1+x}\ge1+\frac18x^2$ for $x\ge0$. Using this inequality for
the factors of $H(t)$ that belong to the coordinates $i$ and $j$, the bound $e^{x/2}/\sqrt{1+x}\ge1$ for the others, and
$\sum_{i'}a_{i'}^2\le\frac34$,
\[
 H(t)\ge e^{-3t^2/8}\Bigl(1+\frac{(a^4+z^4)\,t^4}8\Bigr).
\]
With the probability measure proportional to $\frac12t^2e^{-3t^2/8}\,dt$, of total mass more than
$0.964$, and $\mathsf Z=\frac34t^2$ as in the proof of Lemma~\ref{lem:blockC}, the definition \eqref{eq:Ci}
gives
\[
 C_i\ge0.964\,a\,(a-z)\,z^2\;\E\,\frac{1+\frac18(a^4+z^4)\,t^4}{(1+a^2t^2)(1+\frac14z^2t^2)} .
\]
The functions $1/(1+a^2t^2)$ and $1/(1+\frac14z^2t^2)$ are decreasing in $t$, so the mean of their product
is at least the product of their means, by Chebyshev's inequality for two monotone functions of one variable, and by the Cauchy--Schwarz step in the proof of Lemma~\ref{lem:blockC} each mean
$\E\,1/(1+c\,t^2)=\E\,1/(1+\frac43c\,\mathsf Z)$ is at least $\varrho(c)$. For the term with $t^4$:
$\E t^4=\frac{16}9\cdot15=\frac{80}3$ and $\E t^6/\E t^4=\frac{28}3$, and the function
$x\mapsto1/((1+a^2x)(1+\frac14z^2x))$ is convex on $x\ge0$, so by Jensen's inequality for the measure with
density proportional to $t^4$
\[
 \E\,\frac{t^4}{(1+a^2t^2)(1+\frac14z^2t^2)}\ge\frac{80}3\cdot\frac1{(1+\frac{28}3a^2)(1+\frac73z^2)} .
\]
This proves the first inequality of \eqref{eq:second}. The second follows from
$\varrho(c)\ge1/(1+4c)$, which holds because $(1+7v)(1+3v)\ge1+10v+15v^2$.
\end{proof}

\subsection*{No coefficients between $\beta_k/k$ and $b_{k+2}$}
The next lemma shows that a coordinate at which $C_i-D_i$ is small restricts all the other coefficients.

\begin{lemma}[Separation]\label{lem:separation}
Let $k\ge5$ be odd and let $i$ be a coordinate with $l_i=k$. If $C_i-D_i\le\kappa_k\,p_i^3$, then no $a_j$
with $j\ne i$ lies in the
interval $[\beta_k/k,\,b_{k+2}]$, and
\[
 \sum_{j:\ a_j<\beta_k/k}a_j^2<\tau_k .
\]
\end{lemma}

\begin{proof}
For all odd $k\ge5$ we have
\begin{equation}\label{eq:betab}
 \frac{\beta_k}k<b_{k+2}<b_k .
\end{equation}
For $k=5$ the first inequality is $0.168<\frac5{16}$. For $k\ge7$ it holds because, by
Lemma~\ref{lem:alpha},
\[
 b_{k+2}^2>\frac2{\pi\,(k+2)}>\frac{0.81}{k^2} .
\]
So $a_i>\beta_k/k$, and the coordinate $i$ does not occur in the sum of the second statement. That
statement follows from Theorem~\ref{thm:block}: if the sum were at least $\tau_k$, the theorem would give
$C_i>D_i+\kappa_k\,p_i^3$. It remains to prove the first statement. Suppose that $z=a_j$ lies in
$[\beta_k/k,b_{k+2}]$. For $k\le23$ computation~1 of Section~\ref{sec:checks} shows that
\eqref{eq:seg3} and \eqref{eq:second} give $C_i-D_i>\kappa_k\,p_i^3$. Let $k\ge25$. Then
$\beta_k=0.9$, and $b_l>0.79/\sqrt l$ for all odd $l$ by Lemma~\ref{lem:alpha}. For fixed $a=a_i\ge b_k$ the
function $z\mapsto(a-z)\,z^2$ increases and then decreases on $[0,a]$, so on the interval its minimum is at
an endpoint, and $a\,(a-z)$ increases with $a$. At $z=b_{k+2}$ we have $a-z\ge b_k-b_{k+2}=b_k/(k+1)$ and
\[
 a\,(a-z)\,z^2\ge\frac{b_k^2\,b_{k+2}^2}{k+1}\ge\frac{0.79^4}{k\,(k+1)(k+2)}>\frac{0.34}{k^3}.
\]
At $z=0.9/k$ we have $z\le0.23\,b_k$ and
\[
 a\,(a-z)\,z^2\ge0.77\,b_k^2\cdot\frac{0.81}{k^2}\ge\frac{0.77\cdot0.79^2\cdot0.81}{k^3}>\frac{0.34}{k^3}.
\]
Both bounds need a check at $k=25$ only, because $(1+\frac1k)(1+\frac2k)$ and $0.9/(0.79\sqrt k)$ decrease in
$k$. By \eqref{eq:seg1}, $4a^2\le3p_i\le3/(k-2)$ and $z^2\le\frac34P(z)<0.75/k$. So the second bound of
\eqref{eq:second} gives
\[
 C_i\ge\frac{0.964\cdot0.34}{(1+\frac3{k-2})(1+\frac{0.75}k)\,k^3}>\frac{0.165}{(k-2)^3}\ge(0.125+\kappa_k)\,p_i^3 ,
\]
and $D_i\le\frac18p_i^3$ by \eqref{eq:seg2}. The middle inequality of the last display is equivalent to
\[
 0.964\cdot0.34>0.165\cdot\frac k{k-2}\cdot\frac k{k-2}\cdot\frac{k+1}{k-2}\cdot\frac{k+0.75}{k-2},
\]
where every factor on the right decreases in $k$, so it needs a check at $k=25$ only.
\end{proof}

By \eqref{eq:CD} some coordinate $i$ has $C_i-D_i\le0\le\kappa_{l_i}p_i^3$. Among all coordinates $i$ with
$C_i-D_i\le\kappa_{l_i}p_i^3$ choose one for which $l_i$ is least, call it $i_0$, and let $k=l_{i_0}$. Since
$l_{i_0}$ is least, every coordinate $i$ with $l_i<k$ satisfies $C_i-D_i>\kappa_{l_i}p_i^3$. By
Lemma~\ref{lem:separation}, applied to $i_0$, the coordinates fall into two classes, which in this section
we call
\[
 \text{the \emph{head}: } a_j>b_{k+2},\ \text{hence }l_j\le k+2;\qquad
 \text{the \emph{tail}: } a_j<\beta_k/k,\ \text{hence }l_j>k+2 .
\]
By \eqref{eq:betab} the two classes are disjoint, the coordinate $i_0$ is in the head, and the stated
bounds for $l_j$ hold. By \eqref{eq:seg1} and Lemma~\ref{lem:separation},
\begin{equation}\label{eq:tailmass}
 \sum_{\mathrm{tail}}\frac1{l_j}\le t_*:=\sum_{\mathrm{tail}}p_j\le\frac\pi2\sum_{\mathrm{tail}}a_j^2
 <\frac\pi2\,\tau_k .
\end{equation}

\subsection*{The case $k\le13$}
In this case the theorem follows from Theorem~\ref{thm:smalltail}. Its second hypothesis is provided by the
next lemma.

\begin{lemma}[Weights in the tail]\label{lem:tailweight}
Let $k\ge5$ be odd, $L=k+2$, and let $l>L$ be an active index of a number $a\le0.9/k$. Then
$w_l\le\frac35\,w_L$.
\end{lemma}

\begin{proof}
We have $b_l\le a$ and $w_l=\frac12l\,w_l^2\,b_l<\pi\,b_l$ by Lemma~\ref{lem:alpha}. For
$k\ge7$, Lemma~\ref{lem:alpha} gives $\alpha_L\ge e^{-1/(2L)}\ge1-1/(2L)$ and
\begin{equation}\label{eq:tailweight}
 \Bigl(\frac{w_l}{w_L}\Bigr)^2\le\frac{0.81\,\pi^2}{k^2}\cdot\frac L{2\pi\,\alpha_L}
 \le\frac{0.81\,\pi\,L}{2k^2\,(1-1/(2L))}<0.36 ,
\end{equation}
the last value being largest for $k=7$. For $k=5$, $a\le0.18<b_{19}$ forces $l\ge21$, and
$w_{21}/w_7<0.592$.
\end{proof}

The numbers $\frac\pi2\tau_k$ for $k=5,7,9,11,13$ are less than
$\frac15$, $\frac{11}{100}$, $\frac3{81}$, $\frac3{121}$, $\frac3{169}$, the numbers $M_k$ of
Theorem~\ref{thm:smalltail}. The list $(l_j)$ satisfies the hypotheses \eqref{eq:smallhyp} of that theorem:
the first by \eqref{eq:count}, the third by \eqref{eq:tailmass}, and the second by
Lemma~\ref{lem:tailweight}, since the entries with $l_j>k+2$ are those of the tail, where
$a_j<\beta_k/k\le0.9/k$. So the dual inequality
holds for this list with the majority condition, and by Proposition~\ref{prop:dual} and
$\sum_jP(a_j)=1$ the function $g$ is an odd majority.

\subsection*{The case $k\ge15$: the head}
Let $z_0$ be the smallest head coefficient, and let $q$ be the odd number with
$b_{q+2}\le z_0<b_q$. Since $b_{k+2}<z_0\le a_{i_0}<b_{k-2}$, we have $q\in\{k-2,k\}$, so $q\ge13$. Every
head coordinate $j$ has $l_j\le q+2$, so by \eqref{eq:count} the head has at most $q-1$ coordinates. The
bounds below depend on the smallest head coefficient and are therefore stated in terms of $q$. Let
$q^*=\max(q,15)\le k$.

Let $i$ be a head coordinate with $l_i<q$. Then $l_i<k$, so $C_i-D_i>\kappa_{l_i}p_i^3$ by the choice of
$k$, and likewise $C_j-D_j>0$ for every coordinate $j$ with $l_j<k$. For $j$ with $l_j\ge k$ we have
$D_j-C_j\le D_j\le p_j/(8\,(q^*-1)(q^*-2))$ by \eqref{eq:seg3}. So \eqref{eq:CD} gives
\begin{equation}\label{eq:eleven}
 \kappa_{l_i}\,p_i^3<C_i-D_i\le\sum_{j\ne i}(D_j-C_j)\le\frac{1-p_i}{8\,(q^*-1)(q^*-2)}\qquad(l_i<q).
\end{equation}
The right side of the bound in the next lemma is negative for $p_i$ close to $1/(q+2)$ and positive for
larger $p_i$.

\begin{lemma}[Head coordinates]\label{lem:headentry}
Every head coordinate $i$ satisfies
\begin{equation}\label{eq:headentry}
 C_i-D_i\ge\frac1{10\,q}\Bigl[\Bigl(1-\frac4{5q}\Bigr)p_i-\frac1q\Bigr].
\end{equation}
\end{lemma}

\begin{proof}
Write $p=p_i$, $a=a_i$, $l=l_i\le q+2$, and use the notation \eqref{eq:segment}.

\emph{The case $l=q+2$.} Here $p=(q+2\xi)/(q\,(q+2))$ and $1/q-p=2(1-\xi)/(q\,(q+2))$. Since $C_i\ge0$ and
$D_i\le p\,\xi(1-\xi)/(2q^2)$ by \eqref{eq:seg3}, it suffices that
$p\,\xi(1-\xi)/(2q^2)\le\frac1{10q}\bigl[\frac1q-p+\frac{4p}{5q}\bigr]$, that is,
\[
 \frac{\xi\,(1-\xi)}2\le\frac1{10}\Bigl(\frac45+\frac{2q\,(1-\xi)}{q+2\xi}\Bigr).
\]
Since $2q/(q+2\xi)\ge\frac{26}{15}$ for $q\ge13$, this follows from
$5\xi(1-\xi)\le\frac45+\frac{26}{15}(1-\xi)$, a quadratic inequality with negative discriminant.

\emph{The case $l\le q$.} The coefficient $z_0$ belongs to another coordinate, and $z_0\le a$. For
$13\le q\le159$ computation~2 of Section~\ref{sec:checks} shows that \eqref{eq:seg3},
\eqref{eq:second} with $z=z_0$, and \eqref{eq:eleven} give \eqref{eq:headentry}. Let $q\ge161$. If $l=q$, then
$p\le1/(q-2)<0.05$. If $l<q$, then \eqref{eq:eleven} excludes $l=5$, where
$\kappa_5p^3\ge0.015/125$, and for $l\ge7$ it gives
\[
 p\le p^*_q:=\Bigl(\frac1{0.32\,(q-1)(q-2)}\Bigr)^{1/3}\le p^*_{161}<0.05 .
\]
The line with slope $w_l$ supports $P$ at $a$, so $w_l\,(a-z_0)\ge p-P(z_0)\ge p-1/q$. Also
$a/w_l\ge\frac12l\,b_l^2>1/\pi$ and $z_0^2\ge b_{q+2}^2>2/(\pi\,(q+2))$, while $4a^2\le3p$ and
$z_0^2\le\frac34P(z_0)\le0.75/q$ by \eqref{eq:seg1}. So the second bound of \eqref{eq:second} gives
\begin{equation}\label{eq:thirteen}
 C_i\ge\frac{p-1/q}q\cdot\frac{0.964\cdot2q}{\pi^2\,(q+2)(1+3p)(1+0.75/q)}\ge0.166\,\frac{p-1/q}q .
\end{equation}
In the last step $3p\le0.15$, and $2q/((q+2)(1+0.75/q))$ increases with $q$, so the constant was evaluated at
$q=161$. If $l=q$, then $q\,(p-1/q)/p=2q\xi/(q-2+2\xi)\ge2\xi$, and \eqref{eq:seg3} gives
\[
 \frac{q^2D_i}p\le\frac12\Bigl(\frac q{q-2}\Bigr)^2\xi\,(1-\xi)\le0.513\,\xi\,(1-\xi)\le0.08+0.132\,\xi ,
\]
the last inequality being valid for all real $\xi$. So
$D_i\le0.066\,(p-1/q)/q+0.08\,p/q^2$, and with \eqref{eq:thirteen} this is \eqref{eq:headentry}. If
$l<q$, then $1/(q-2)\le p\le p^*_q$, and
\begin{equation}\label{eq:fourteen}
 \frac{q\,p^2}{1-1/(q\,p)}\le0.514 .
\end{equation}
The left side, as a function of $p>1/q$, decreases and then increases, so it is largest at an
endpoint. At $p=1/(q-2)$ it is $\frac12(q/(q-2))^2\le0.514$. At $p=p^*_q$, the number $q\,p^{*2}_q$ decreases
and $q\,p^*_q$ increases with $q$, so the value is at most its value at $q=161$, which is less than
$0.47$. By \eqref{eq:seg2} and \eqref{eq:fourteen},
$D_i\le\frac18p^3\le\frac{0.514}8\,(p-1/q)/q$, and with \eqref{eq:thirteen},
$C_i-D_i\ge0.1\,(p-1/q)/q$, which implies \eqref{eq:headentry}.
\end{proof}

\subsection*{The case $k\ge15$: the sums over the head and the tail}
Sum \eqref{eq:headentry} over the head. The head has at most $q-1$ coordinates, and
$\sum_{\mathrm{head}}p_i=1-t_*$ with $t_*<\frac\pi2\,k^{-2}$ by
\eqref{eq:tailmass}, and $\frac\pi2\,k^{-2}<\frac{11}7\,q^{-2}$ because $\pi<\frac{22}7$ and $q\le k$. So
\[
 \sum_{\mathrm{head}}(C_i-D_i)\ge\frac1{10q}\Bigl[\Bigl(1-\frac4{5q}\Bigr)(1-t_*)-\frac{q-1}q\Bigr]
 \ge\frac1{10q}\Bigl[\frac1{5q}-\frac{11}{7q^2}\Bigr]>\frac{0.007}{q^2},
\]
the last step because $q\ge13$. On the tail, $C_j\ge0$ and, by \eqref{eq:seg2},
\[
 \sum_{\mathrm{tail}}D_j\le\frac18\sum_{\mathrm{tail}}p_j^3\le\frac{t_*^3}8<\frac{0.49}{q^6}.
\]
Hence $\sum_i(C_i-D_i)>0.007/q^2-0.49/q^6>0$, which contradicts \eqref{eq:CD}. So the case $k\ge15$ does
not occur, and Theorem~\ref{thm:main} is proved.

\section{The computations}\label{sec:checks}

Four steps of the proof were verified by computer: Lemma~\ref{lem:separation} for $k\le23$
(computation~1), Lemma~\ref{lem:headentry} for $13\le q\le159$ (computation~2),
Theorem~\ref{thm:smalltail} (computation~3), and Theorem~\ref{thm:block} for $k\le39$ (computation~4). All
of them use exact arithmetic with rational numbers. In addition the proof uses numerical inequalities
between explicit numbers. The numbers of cases reported below were
obtained with the program \texttt{odd\_majority\_checks.py} that accompanies the paper. It is written in
Python, uses only exact rational arithmetic from the standard library, and performs all the verifications
of this section in a few seconds. As a test, the program can also be run on seven altered versions of the verifications,
and each of the seven gives the opposite verdict.

\subsection*{Numerical comparisons}
The numerical inequalities quoted in Sections~\ref{sec:lattice} to~\ref{sec:main}, apart from those that are
immediate, involve rational numbers, $\pi$, values of the exponential function, and a few square and cube
roots. Inequalities with roots were compared after raising both sides to a power. For inequalities that are
claimed for all $k$ or all $q$ from some point on, the text gives the monotonicity, and the first case was
verified. The expansion that gives the polynomials $p_0$ and $q_0$ of Lemma~\ref{lem:trig} and the
statements about them were verified in the same way. The verification is in rational arithmetic with the
bounds
\[
 3.14159<\pi<\tfrac{355}{113},\qquad\sum_{i=0}^{40}\frac{x^i}{i!}\le e^x\le\sum_{i=0}^{40}\frac{x^i}{i!}
 +\frac{2\,x^{41}}{41!}\quad(0\le x\le21),
\]
and with $\sqrt2<1.41422$ and $\sqrt5<2.24$, the latter for $\cos\frac{3\pi}5=\frac14(1-\sqrt5)$. For
example, $F(0.313)>0.182$ in \eqref{eq:rowsnum} is verified in the form
$\frac14-\bigl(3.14159\sum_{i\le40}x^i/i!\bigr)^{-1}>0.182$ with $x=\frac12(3.14159)^2\cdot0.313$. The
source of the program names the $71$ groups of comparisons it makes. The two sides differ by
less than $10^{-4}$ in $F(0.313)>0.182$ and in the bounds
$\frac{81}{64}(0.113)^2<0.0162$, $\frac{81}{64}(0.300)^2<0.1140$, $\frac{81}{64}(0.313)^2<0.1240$ of
Section~\ref{sec:lattice}, in $\alpha_5'<0.1045$, $2\alpha_5'<0.209$ and
$\frac4{72}+\frac1{81}<0.068$ of Section~\ref{sec:order}, and in $1-\alpha_3<0.1512$,
$\frac16\alpha_3^2>0.12$ and $\Phi(2.2)>0.0139$ of Section~\ref{sec:half}.

\subsection*{Computations 1 and 2}
Both use the following enclosures. Let $j\ge5$ be odd and let $a$, $p$, $\xi$ be as in
\eqref{eq:segment}. Let $[\xi_-,\xi_+]\subset[0,1]$, let $a_\pm$, $p_\pm$ be the values of $a$, $p$ at
$\xi_\pm$, and let $\hat\xi$ be the point of $[\xi_-,\xi_+]$ nearest to $\frac12$. Let $[z_-,z_+]$ be an
interval with $0<z_-\le z_+\le a_-$. Put
\begin{align*}
 D^+&=\frac{p_+\,\hat\xi\,(1-\hat\xi)}{2\,(j-2+\xi_-)^2}\Bigl(1-\frac4{\frac{22}7\,j^2b_j^2}\Bigr),\\
 C^-&=0.964\,a_-\,\min_{x\in\{z_-,z_+\}}(a_--x)\,x^2\,
 \Bigl[\varrho(a_+^2)\,\varrho\Bigl(\frac{z_+^2}4\Bigr)
 +\frac{10\,(a_-^4+z_-^4)}{3\,(1+\frac{28}3a_+^2)(1+\frac73z_+^2)}\Bigr],
\end{align*}
with the function $\varrho$ of Lemma~\ref{lem:second}. If $\xi\in[\xi_-,\xi_+]$ and $i$ is a coordinate
with $a_i=a$, then $D_i\le D^+$ by \eqref{eq:seg3} and $\pi<\frac{22}7$. If moreover some $a_{j'}$ with $j'\ne i$
lies in $[z_-,z_+]$, then $C_i\ge C^-$ by \eqref{eq:second}: the function $\varrho$ is decreasing, because the numerator of its derivative with respect to $v$ is
$-3-30v-105v^2$; $a\,(a-z)\,z^2$ increases with $a\ge z$; and $(a_--x)\,x^2$ increases and then decreases
on $[0,a_-]$. In both
computations the interval $[0,1]$ of $\xi$ is bisected until a test succeeds on every piece, and at most
$18$ successive bisections are allowed.

\emph{Computation 1.} For odd $k$ with $5\le k\le23$ take $j=k$ and $[z_-,z_+]=[\beta_k/k,\,b_{k+2}]$. For
$k=5$ this interval of $z$ is divided into $128$ equal parts and each part is treated separately. The test
on a piece $[\xi_-,\xi_+]$ is
\[
 C^--D^+>\kappa_k\,p_+^3 .
\]
It succeeded on $889$ pieces in all. This proves the first statement of Lemma~\ref{lem:separation} for
$k\le23$.

\emph{Computation 2.} For odd $q$ with $13\le q\le159$ and odd $j$ with $5\le j\le q$ take
$[z_-,z_+]=[b_{q+2},b_q]$, which contains $z_0$, and let $q^*=\max(q,15)$. On a piece $[\xi_-,\xi_+]$ let
$G=C^--D^+$, and if $j<q$ replace $G$ by $\max(G,\kappa_j\,p_-^3)$; since $C_i-D_i>\kappa_{l_i}p_i^3$ for $l_i<q$ by the choice of $k$, we have $C_i-D_i\ge G$ in
both cases. If $j<q$ and
\[
 G>\frac{1-p_-}{8\,(q^*-1)(q^*-2)},
\]
then no head coordinate $i$ with $l_i=j$ has $\xi$ in this piece, by \eqref{eq:eleven}, and the piece is
excluded. Otherwise the test is
\[
 G\ge\frac1{10\,q}\Bigl[\Bigl(1-\frac4{5q}\Bigr)p_+-\frac1q\Bigr],
\]
which implies \eqref{eq:headentry} on the piece. In all, $1940$ pieces were excluded and the test succeeded
on $2160$ pieces. This proves Lemma~\ref{lem:headentry} for $13\le q\le159$ and $l_i\le q$.

\subsection*{Computation 3}
For $k\in\{7,9,11,13\}$ let $L=k+2$ and let $M_k$ be as in \eqref{eq:smallhyp}. The computation runs over
all nondecreasing lists $I=(l_1,\dots,l_m)$ of odd integers with $5\le l_i\le L$ and $1\le m\le k-1$ such
that $\#\{i:l_i\le r\}\le r-3$ for all odd $r$ with $5\le r\le L$, and such that, with
$r_0=\sum_i1/l_i$,
\[
 r_0<1\qquad\text{and}\qquad r_0+M_k>1-\frac2{l_1} .
\]
For $k=7$ the lists with all entries in $\{5,7\}$, the lists with all entries in $\{7,9\}$, and the list
$(5,7,7,7,9)$ are omitted. There are $19$, $168$, $825$ and $3593$ lists for $k=7,9,11,13$. For each list
the distribution of $\abs Y$, $Y=\sum_iw_{l_i}X_i$, is computed exactly, with the values of $\abs Y$ as
integer multiples of $1/d$ for a common denominator $d$ of the weights. With $r_*=\min(M_k,1-r_0)$ and
$\frac{355}{113}$ in place of $\pi$, the two sides of \eqref{eq:lambda} are evaluated exactly at
$\lambda=1+i/128$ for $i=0,1,2,\dots$ until \eqref{eq:lambda} holds. For every list this happens for some
$i\le25$, and $i=25$ is needed for the lists $(5,5,7,9)$ and $(5,7,7,9)$ with $k=7$. Since the left side of \eqref{eq:lambda} increases with the number put in place of $\pi$, the inequality
with $\frac{355}{113}$ implies \eqref{eq:lambda}. This proves the statement on lists in the proof of
Theorem~\ref{thm:smalltail}.

For the list $I=(5,7,7,7,9)$, with $k=7$, no $\lambda\ge1$ satisfies \eqref{eq:lambda}. To verify this,
put $3.14159$ in place of $\pi$, which makes the left side smaller, and let $\Delta(\lambda)$ be the left
side minus the right side. On an interval $[\lambda_1,\lambda_2]$ the maximum over $\mathcal S$ is at least
its value at $\lambda_2$, and $(\lambda-1)\,r_*$ is at least its value at $\lambda_1$, so
$\Delta\ge\Delta(\lambda_2)-(\lambda_2-\lambda_1)\,r_*$ there. This lower bound is positive on each of the
intervals $[1+(i-1)/4096,\,1+i/4096]$ with $1\le i\le N_0$, where $N_0$ is the least integer with
$N_0\,r_*/4096>1+r_0-\E\abs Y$. For $\lambda\ge1+N_0/4096$ the empty part alone gives
$\Delta(\lambda)\ge\E\abs Y+(\lambda-1)\,r_*-1-r_0>0$. The identities used for this list in the proof of
Theorem~\ref{thm:smalltail} were checked in the same arithmetic.

\subsection*{Computation 4}
For odd $k$ with $5\le k\le39$ let $\beta_*=\beta_k/k$, $\tau=\tau_k$, $\kappa=\kappa_k$, and let $h$ be as in
\eqref{eq:htable}. Let $u_-$ be the largest multiple of $10^{-6}$ that is at most $\sqrt\tau$, and let $u_+$
be the smallest multiple of $10^{-6}$ that is larger than $\sqrt{\tau+\beta_*^2}$. First, $2h\,u_+<3\,b_k$,
which gives the first inequality of \eqref{eq:blockcert} because $a\ge b_k$. For $u=u_-$ and for $u=u_+$,
the difference of the two sides of the second inequality of \eqref{eq:blockcert}, multiplied by
$8\,(1+10y+15y^2)(k-2+\xi)^4$, is a polynomial $\Pi(\xi)$ of degree $14$ with rational coefficients, by
\eqref{eq:segment}, \eqref{eq:Edef}, \eqref{eq:Qlower} and $y=\frac43a^2$. If
$\Pi(\xi)=\sum_{i=0}^{14}\mathsf c_i\xi^i$, then
$\Pi(\xi)=\sum_{l=0}^{14}\mathsf d_l\binom{14}l\xi^l(1-\xi)^{14-l}$ with
\[
 \mathsf d_l=\sum_{i=0}^l\frac{\binom li}{\binom{14}i}\,\mathsf c_i ,
\]
so $\Pi>0$ on $[0,1]$ if all $\mathsf d_l$ are positive. If some $\mathsf d_l$ is not positive, the interval
is divided at
its midpoint, the corresponding numbers for the two halves are computed by repeated averaging of
neighbouring numbers (de Casteljau's algorithm), and the criterion is applied to each half. All $36$
polynomials passed, with $45$ subintervals in all. By the concavity noted after \eqref{eq:blockcert}, this
proves Theorem~\ref{thm:block} for $5\le k\le39$.

\section{Proofs of the corollaries}\label{sec:conseq}

The inequality of Corollary~\ref{cor:dual} is equivalent to that of Theorem~\ref{thm:main} by a proposition of
Ky and Dang \cite[Proposition~III.1.2]{KDS}, and its case of equality is proved here. The proofs of
Corollaries~\ref{cor:convex} and~\ref{cor:mean} are those of Ky and Dang \cite[Appendix~A]{KD}.

\begin{proof}[Proof of Corollary~\ref{cor:dual}]
The inequality follows from Theorem~\ref{thm:main} by the last statement of
Proposition~\ref{prop:dual}. Suppose that equality holds for a list $l_1,\dots,l_m$, and let $g$ and
$a_i=\widehat g(i)\ge0$ be as in the proof of that statement: $g$ is the sign of $\sum_iw_{l_i}x_i$, with
the value $1$ where the sum is $0$. There
\[
 \E\Bigl|\sum_iw_{l_i}X_i\Bigr|=\sum_iw_{l_i}a_i\le\sum_i\Bigl(P(a_i)+\frac1{l_i}\Bigr)\le1+\sum_i\frac1{l_i},
\]
so both inequalities are equalities. The second gives $\sum_iP(a_i)=1$, so $g$ is an odd majority on a set
$S$ by Theorem~\ref{thm:main}. The first gives $w_{l_i}a_i-1/l_i=P(a_i)$ for all $i$. For $i\notin S$ this would read $-1/l_i=0$, so $S$ is the whole
list, $m$ is odd, and $a_i=b_m$. The odd $l\ge3$ with $w_l\,b_m-1/l=P(b_m)$ are the active indices of $b_m$, that is, $m$ (if $m\ge3$)
and $m+2$. So every $l_i$ is $m$ or $m+2$.

Conversely let $m$ be odd and $l_i\in\{m,m+2\}$ for all $i$. By \eqref{eq:ratios}, $w_m/w_{m+2}=1+1/(m+1)$,
so the weights divided by $w_{m+2}$ differ from $1$ by at most $m/(m+1)<1$ in total, and
$\sum_iw_{l_i}x_i$ has the sign of $\sum_ix_i$ at every point. Hence the left side is
$\sum_iw_{l_i}\,b_m$, and $w_l\,b_m=1/m+1/l$ for $l=m$ and for $l=m+2$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:convex}]
Let $K$ be the supremum on the right. An odd majority on $j$ coordinates has
$\sum_i\Psi(a_i)=j\,\Psi(b_j)$, so the left side is at least $K$. Let $K<\infty$. Then
$\Psi(b_j)\le K/j=K\,P(b_j)$ for all odd $j$. On each interval $[b_{j+2},b_j]$ the function $\Psi$ is
convex and $P$ is linear, so $\Psi\le K\,P$ there, and $\Psi(0)=0$. Hence
$\sum_i\Psi(a_i)\le K\sum_iP(a_i)\le K$ by Theorem~\ref{thm:main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mean}]
Let $X_0$ be a further independent sign, and let
\[
 \tilde g(x_0,x)=x_0\,g(x_0x_1,\dots,x_0x_n).
\]
The vector $(X_0X_1,\dots,X_0X_n)$ is uniformly distributed and independent of $X_0$. So
$\E[X_0\,\tilde g]=\E g(X)$, and $\E[X_i\,\tilde g]=\E[X_i\,g(X)]$ for $i\ge1$. Theorem~\ref{thm:main} for
$\tilde g$ is the first statement. For the second, the function $a^2/P(a)$ is nondecreasing on $(0,1]$:
on $[b_j,b_{j-2}]$ its derivative has the sign of $a\,(w_j\,a-2/j)$ by \eqref{eq:Pline}, and
$w_j\,a\ge w_j\,b_j=2/j$. So $a_i^2\le P(a_i)\,t^2/P(t)$, and the sum of the numbers $P(a_i)$ is at most
$1-P(\abs{\E g(X)})$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:affine}]
For $m=0$ the claim is $P(\abs{\widehat f(y_0)})\le1$, which holds because $P\le1$. Let $m\ge1$. For
$y\in\{0,1\}^N$ let $\chi_y(x)=\prod_{i:\,y_i=1}x_i$. Then $\chi_y\chi_{y'}=\chi_{y+y'}$, and the
function $f_0=f\,\chi_{y_0}$ has $\widehat{f_0}(y)=\widehat f(y+y_0)$. The vectors
$v_r=y_r+y_0$, $1\le r\le m$, are linearly independent, so the random variables
$\chi_{v_1}(X),\dots,\chi_{v_m}(X)$ are independent signs with mean $0$. Let
$g(s_1,\dots,s_m)$ be the conditional mean of $f_0(X)$ given $\chi_{v_r}(X)=s_r$ for all $r$. Then
$g\colon\{-1,1\}^m\to[-1,1]$, the mean of $g$ is $\widehat{f_0}(0)=\widehat f(y_0)$, and
$\widehat g(r)=\E[f_0(X)\,\chi_{v_r}(X)]=\widehat f(y_r)$. Corollary~\ref{cor:mean} for $g$ is the claim.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:greedy}]
We have $M>0$ because $\sum_y\widehat f(y)^2=1$. Each element of $\mathcal I$ lies outside the affine span
of the elements of $\mathcal I$ listed before it, so the elements of $\mathcal I$ are affinely independent.
By Corollary~\ref{cor:affine} the sum of the numbers $P(\abs{\widehat f(y)})$ over $y\in\mathcal I$ is at
most $1$, and
\[
 \widehat f(y)^2\le P\bigl(\abs{\widehat f(y)}\bigr)\,\frac M{P(\sqrt M)}
\]
because $a^2/P(a)$ is nondecreasing. This proves \eqref{eq:labels}.

Let $N=j$ be odd and let $f$ be the majority function. Then
$\widehat f(0)=0$, and $\abs{\widehat f(y)}\le b_j$ for all $y\ne0$: if $y_i=1$ and $e_i$ is the $i$th unit
vector, then $\widehat f(y)=\E[\partial_if\,\chi_{y+e_i}]$, and $\E\abs{\partial_if}=b_j$. So $M=b_j^2$. The
elements with $\widehat f(y)^2=M$ are listed first. Those of them that belong to $\mathcal I$ are affinely
independent and have the same affine span as all of them. This span contains the $j$ unit vectors, which are
affinely independent, so at least $j$ of these elements belong to $\mathcal I$. Hence the left side of
\eqref{eq:labels} is at least $j\,b_j^2$, and the right side is $b_j^2/P(b_j)=j\,b_j^2$.
\end{proof}

\end{document}